\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[letterpaper,margin=1.08in,headheight=15pt,headsep=19pt,footskip=25pt]{geometry}
\usepackage{amsmath,booktabs,microtype,fancyhdr,tikz,hyperref}
\definecolor{ink}{HTML}{172635}
\definecolor{sea}{HTML}{006660}
\definecolor{light}{HTML}{E4EFED}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=sea,pdfauthor={Justin Candler},
pdftitle={When Two States Are Too Few — Sharp Asymptotics for the Cost of Splitting Forecast Laws in Robust Policy Evaluation},
pdfsubject={Two transition diameters in finite-horizon policy evaluation. Working paper.}}
\newcommand{\done}{\unskip\nobreak\hfill\hbox{\rule{5pt}{5pt}}\par}
\newcommand{\topic}[1]{\par\medskip\noindent\textit{#1}\enspace}
\newcommand{\proof}{\topic{Proof.}}
\newcommand{\tv}{\operatorname{TV}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\definecolor{gold}{HTML}{A65319}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3.3ex plus -.6ex minus -.2ex}{1.6ex plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.35ex plus -.4ex minus -.15ex}{.92ex plus .2ex}{\normalfont\normalsize\bfseries}}
\makeatother
\begin{document}
\thispagestyle{empty}
\vspace*{.38in}
\begin{center}
{\fontsize{26}{31}\selectfont\bfseries When Two States Are Too Few\par}
\vspace{13pt}
{\large Sharp Asymptotics for the Cost of Splitting Forecast Laws\\[3pt]in Robust Policy Evaluation\par}
\vspace{22pt}
{\large Justin Candler\par}
\vspace{3pt}
Nous Enterprises LLC\par
\vspace{9pt}
{\small Working paper, revision 6.1 $\cdot$ 21 December 2026\par}
\end{center}
\vspace{20pt}
\begin{list}{}{\leftmargin=.28in\rightmargin=.28in}
\item[]\begin{center}\textbf{Abstract}\end{center}
\noindent At each state and date, a forecast specifies both immediate loss and the distribution of the next state. How much can a fixed policy's estimated exposure rise if we maximize these effects separately? Let $D_n(T)$ be the worst ratio of the split estimate to the estimate using one forecast for both effects, over $T$ dates and at most $n$ states. Losses lie in $[0,1]$ and the shared estimate is at least one. Total variation between transition rows at a given date is bounded by $\alpha$ within each menu and $\beta$ across all menus. At $(\alpha,\beta)=(1/4,1/2)$ we prove
\[
 \lim_{T\to\infty}\frac{D_3(T)}{\ln T}=
 c=\frac{153-\sqrt{17}}{68\ln(80-16\sqrt{17})}\approx0.828922 .
\]
This exceeds the two-state coefficient by $14.91\%$. A three-date cycle attains the leading rate. Ordering shared values at each date lets 26 inequalities track a changing reference state, even when the rows have no common support point. In this model the ratio is bounded by $c\ln(T/J)+4.0241$ for every positive shared estimate $J$.

For three-state blocks with an absorbing reference and common resets at the same diameters, the worst ratio is $c(\ln T-\ln\ln T)+O(1)$. The unrestricted second-order term remains open. For two states and $0<\alpha\le\beta<1$, the worst ratio is $(\ln T-\ln\ln T)/\ln(1/\eta)+O(1)$, where $\eta=\max\{\alpha,\beta^{\beta/\alpha}\}$. If $\alpha<\beta$ and $\beta\ge1/2$, we prove $\liminf D_3(T)/\ln T>\lim D_2(T)/\ln T$. Lean verifies the unrestricted benchmark limit, the block expansion and the two-choice reduction.

\end{list}
\clearpage
\section{Two sources of variation}

Suppose an ordering rule leaves a store with just enough stock to meet ordinary demand. A high-demand forecast gives the largest shortage loss today. A different forecast leaves more stock exposed to spoilage tomorrow. Adding the two worst outcomes produces a conservative estimate, but no single demand law need deliver both. How much can that choice of two forecasts inflate the estimate over a long horizon?

For a concrete example, suppose tomorrow's values are $(1,0,0)$ under both evaluations. One forecast incurs no loss and assigns probability $1/2$ to the first state. The other incurs loss $1/4$ and assigns probability $1/4$ to that state. Both put the remaining mass on the third state. Each forecast costs exactly $1/2$. Taking the larger loss and the larger continuation separately gives $3/4$. The resulting $50\%$ increase arises even though the two forecasts agree on total cost.

Consider two models subject to identical limits on forecast disagreement. In one, a store is either empty or stocked. In the other, a second stocked state is available. At the diameter pair $(1/4,1/2)$ the largest two-state ratio grows with coefficient $1/\ln 4$, about $0.721$, on $\ln T$. With three states and unit exposure floor, the exact coefficient is $0.828922\ldots$. The difference grows with the horizon even though the policy stays fixed. This is a comparison of worst cases across model classes. It does not predict the effect of refining a particular store's inventory categories.

The distinction turns on what a state can remember. Relative to a baseline, two states leave one place to carry future exposure. A third lets one state preserve that exposure while another accumulates losses. Section~4 shows how to bring the two effects together at the end of a cycle.

We distinguish the exposure $J_T$ obtained by choosing a feasible pair of loss and transition row from the upper bound $S_T$ obtained by separating its coordinates. Each evaluation may select a new law for every state and date. Section~\ref{sec:checks} realizes the benchmark cycles in a one-unit inventory model with uncertain demand and routing. General menus allow a wider range of dependence than that example.

In the common-diameter model of Candler~\cite{companion}, the worst ratio above a positive exposure floor has the same first two asymptotic terms for every fixed state budget of at least two. Here we distinguish a within-state diameter $\alpha$ from a diameter $\beta$ across all rows at a date. The difference matters because the cost of collecting today's loss is controlled by $\alpha$, while the persistence of an exposure difference between states is controlled by $\beta$.

\topic{Main results.} The number of states matters even when every forecast menu has just two entries. Section~2 shows why two entries suffice. With two states a scalar profile tracks how much of a remaining difference can be converted into loss. Integrating the profile gives a factor $1/R$ beyond exponential decay at multiplier $R$. Section~4 shows where a third state improves the rate. At the benchmark diameters, the cycle in Section~5 determines the weights of an invariant family in Section~6. The correction $-\ln\ln T$ reappears there for a different reason. Only blocks longer than $R$ can produce positive excess over $R$ times shared exposure. The horizon pays for every such block.

The central step is to remove the reset assumption. In Section~\ref{sec:unrestricted}, two cumulative probabilities give a baseline that works simultaneously for all rows at a date. Subtracting it leaves a pair of effective coordinates that the same 26 inequalities can control. The argument costs a single tangent intercept per date and proves a sharp leading coefficient. The second-order term for general rows remains open.

\subsection{Relation to earlier work}
Iyengar~\cite{iyengar} studies the conditions under which robust dynamic programming recursions remain valid. Wiesemann, Kuhn and Rustem~\cite{wkr} study ambiguity sets for robust Markov decision processes and conditions for tractability. Goyal and Grand-Cl\'ement~\cite{goyal} allow uncertainty shared across transition rows through common factors. Here the feasible sets at distinct states and dates can always be selected independently. The dependence under investigation is inside one local choice. It persists even for a fixed policy with no optimization over the controller's actions.

Xu and Mannor~\cite{xu} model joint uncertainty in rewards and transitions. In our notation splitting replaces a set of feasible pairs by the product of its two projections at the point of evaluation. The distinction is local. Li and Shapiro~\cite{li} compare static and game formulations under different forms of rectangularity. Grand-Cl\'ement, Si and Wang~\cite{grand} study simultaneous solvability in robust dynamic programming. Our two local maxima can conflict even when no choice constrains another state's options. Likewise, our inventory policy never changes, so the gap can arise without the reoptimization studied by Xin and Goldberg~\cite{xin}.

Bertsimas et al.~\cite{bertsimas} bound the benefit of coupling uncertainty across constraints in robust and adaptive optimization. Here one stage's loss and transition are coupled by a common law. The repeated effect of discarding that dependence is the quantity to be bounded.
Gorissen and den Hertog~\cite{gorissen} examine losses of accuracy when reformulating robust constraints involving sums of maxima. In a sequential problem the same local separation also changes which future losses a law can reach. Total variation controls persistence of a difference through the classical contraction of the span seminorm, as in Gaubert and Qu~\cite{gaubert}. A bound on this span alone does not distinguish the two diameters or explain the logarithmic correction. Our proof uses the fact that with two states there is at most one nonzero contribution after centering on the lower shared value.

The construction in Section~6 also has a methodological precedent. Invariant polytope algorithms start with a candidate extremal matrix product and seek a finite family closed under all competing products~\cite{gp}. Here the product suggests which linear combinations of the values to track. The closure test changes because each combination is constrained by a curved logarithmic boundary. Two different weights, one for mass and one for the intercept of a tangent, make a finite certificate possible.

\section{The model and the two-state theorem}
Let $E$ be a nonempty finite set. For each state $i$ and each date, a nonempty compact menu $\mathcal M_i$ consists of pairs $(l,P)$ with $0\le l\le1$ and $P$ a probability row on $E$. Dates are indexed backwards. The menu used in the update from $t$ to $t+1$ may depend on $t$. Starting from $J_0=S_0=0$, set
\begin{align}
J_{t+1}(i)&=\max_{(l,P)\in\mathcal M_i}\{l+PJ_t\},\label{eq:j}\\
S_{t+1}(i)&=\max_{(l,P)\in\mathcal M_i}l+
             \max_{(l,P)\in\mathcal M_i}PS_t .\label{eq:s}
\end{align}
Here $Pf=\sum_i P_i f(i)$. For $\tv(P,Q)=\tfrac12\sum_i|P_i-Q_i|$, suppose
\[
 \tv(P,Q)\le\alpha\quad\text{within each menu},\qquad
 \tv(P,Q)\le\beta\quad\text{across menus},
 \qquad 0<\alpha\le\beta<1.
\]
Both bounds apply at a common date. Rows at different dates need not be close. In particular, a date with the same deterministic row at every state is admissible.

For $[u]_+=\max(0,u)$, a real multiplier $R\ge1$, a floor $j_0>0$ and an integer state budget $n$, put
\begin{align}
 A_n(R)&=\sup_{T\ge1,\, |E|\le n,\,i}
       \frac{[S_T(i)-RJ_T(i)]_+}{T},\label{eq:A}\\
 D_n(T)&=\sup_{|E|\le n,\,i:\ J_T(i)\ge j_0}
       \frac{S_T(i)}{J_T(i)}.\label{eq:D}
\end{align}
Both suprema range over all admissible models. In \eqref{eq:D} take $T\ge j_0$, ensuring nonemptiness. Scaling a positive loss cap to one divides the floor by that cap. The first quantity allows exposure arbitrarily close to zero. The second excludes precisely those small denominators.

\subsection{Two forecasts suffice}

\begin{proposition}\label{pr:binary}
For every admissible model there is a model with at most two choices per state and date, the same bounds on loss and variation, and exactly the same $J_t,S_t$ at all dates and states. Its transition rows belong to the convex hull of the corresponding original rows.
\end{proposition}
\proof Fix a date and state along the original recursion, and abbreviate the incoming vectors by $J,S$. Retain a pair $(l_s,p_s)$ maximizing $pS$. Take a pair $(L,p_l)$ maximizing immediate loss and a pair $(l_j,p_j)$ attaining the joint value $j'=l_j+p_jJ$. Then
\[
 p_lJ\le j'-L\le p_jJ.
\]
Choose $q$ on the segment from $p_l$ to $p_j$ with $qJ=j'-L$. If both endpoints agree either will do. The new pair $(L,q)$ attains $j'$ and has $qS\le p_sS$. The retained pair cannot exceed $j'$ in the shared evaluation. Together the two pairs therefore reproduce both updates. Convexity of total variation in each row preserves both diameter bounds, including comparisons with rows replaced at other states. Starting from zero proves the assertion by induction.\done

This argument only needs attainment. It preserves singleton outcomes at seeds and at an absorbing reference state. Thus the reduction applies also to the block class below. A singleton at every state and date would force $J=S$, so two is the least uniform menu size. The construction depends on the incoming values. It need not preserve the Bellman operators on other inputs or keep the joint pairs inside the original feasible set.

\topic{Why simply deleting a forecast can fail.} Seed two states with losses $(1,0)$ and a common transition, giving $J=S=(1,0)$. At the next date write each choice as (loss, probability of the first state). Offer one state
\[
 (0,1/2),\qquad(1/2,1/4),\qquad(7/16,3/8)
\]
and the other just the first entry. At the first state the shared maximum is $13/16$ and the split maximum is one. The shared maximum needs the third entry. The split maximum needs both of the first two. Every nonempty proper subset fails, although retaining the first entry and synthesizing $(1/2,5/16)$ preserves both values. That pair lies outside the original joint convex hull because only the second original choice attained loss $1/2$. One state or one date from zero cannot exhibit this failure.

\subsection{The two-state rate}
\begin{theorem}\label{th:two}
Put $\eta=\max\{\alpha,\beta^{\beta/\alpha}\}$ and $\lambda=\ln(1/\eta)$. For fixed diameters, as $R\to\infty$ through real values and $T\to\infty$ through integers,
\[
 A_2(R)=\Theta_{\alpha,\beta}\left(\frac{\eta^R}{R}\right),
 \qquad
 D_2(T)=\frac{\ln T-\ln\ln T}{\lambda}+O_{\alpha,\beta,j_0}(1).
\]
\end{theorem}

To see why the polynomial factor matters, observe that $D_2(T)\le R+TA_2(R)/j_0$. A purely exponential estimate would allow $R$ of order $(\ln T)/\lambda$. The factor $1/R$ allows a smaller cutoff by an unbounded amount. The question is how to obtain that factor uniformly over menus that change arbitrarily.

\subsection{A two-state lower construction}
Start with a live state and an inactive state. At the final date the live state incurs unit loss and the inactive state incurs zero. Both transition to the inactive state. Fix $p\in[\alpha,\beta]$. If the current shared and split continuation values of the live state are $H,Z$, prepend a date with the following two choices there, written as loss and probability of returning to the live state.
\[
                 (0,p),\qquad (\alpha H,p-\alpha).
\]
The inactive state has zero loss and remains inactive. The first row reaches the live state as often as possible. The second trades exactly $\alpha$ of this probability for immediate loss. The two shared values tie at $pH$, but the split value is $pZ+\alpha H$. The choice of losses specifies a deterministic sequence of menus in advance, since after $j$ steps the shared value is $p^j$.

After $k$ such steps, a block of length $k+1$ gives
\begin{equation}
       J=p^k,\qquad S/J=1+k\alpha/p .\label{eq:ramp}
\end{equation}
The bounds on both diameters and on loss hold at each step. The rate associated with this choice of $p$ is $p^{p/\alpha}$. The function $p\ln(1/p)$ is concave, so its minimum on the interval occurs at an endpoint. Consequently
\begin{equation}
 \lambda=\min_{\alpha\le p\le\beta}\frac{p\ln(1/p)}{\alpha},
 \qquad p\exp(\lambda\alpha/p)\le1.\label{eq:rate}
\end{equation}
Choose a minimizing endpoint and $k=\lceil Rp/\alpha\rceil$. Then $S-RJ\ge p^k\ge p\eta^R$ and $k+1\le Rp/\alpha+2$. This gives the lower bound in \eqref{eq:A} for two states.

\begin{lemma}[Repetition above a floor]\label{lem:rep}
Suppose a block, available for every integer $k\ge1$, lasts $dk+1$ dates and gives $J=u^k$, $S/J=1+kw$ from a designated state, for fixed integer $d\ge1$, $0<u<1$ and $w>0$. With the same state budget,
\[
 D_n(T)\ \ge\ \frac{w}{\ln(1/u)}(\ln T-\ln\ln T)-O(1).
\]
\end{lemma}
\proof Append a zero-loss date sending every state back to the designated state. After this date the continuation value of the next block is constant across states. Both recursions commute with addition of a constant. Thus $N_k=\lceil j_0u^{-k}\rceil$ copies have shared value $N_k u^k\ge j_0$ and the original ratio. The total length is $T_k=(dk+2)N_k$. For any sufficiently large $T$ select the largest $k$ with $T_k\le T$, then pad at the end with zero losses. From $T_k\le T<T_{k+1}$ we get $\ln T=k\ln(1/u)+\ln k+O(1)$, hence $\ln k=\ln\ln T+O(1)$. Substitution proves the claim.\done

Applying Lemma~\ref{lem:rep} to \eqref{eq:ramp} proves the lower ratio bound in Theorem~\ref{th:two}. The extra reset is a separate date. Placing it alongside other choices on the same date could violate the diameter restriction.

\section{Why changing the exposed state cannot improve the two-state rate}
The argument tracks how far the split value can rise above a multiple of the shared value. Simply summing a bound on this difference over dates loses the factor $1/R$. Instead we track all intermediate multipliers $s\in[0,R]$. When the largest difference increases, a whole interval of intermediate multipliers must pay for that increase.

\subsection{One state remains after centering}
Take $R\ge4$. A single state gives no positive excess. With two states write
\[
 m_t=\min_iJ_t(i),\quad
 \Omega_t=\max_{0\le u\le t,\,i}\{S_u(i)-RJ_u(i)\},
 \quad \Delta_t=\Omega_{t+1}-\Omega_t .
\]
The maximum includes zero. Choose $H_t$ maximizing $J_t$ and set
\[
 x_t=J_t(H_t)-m_t,\qquad z_t=[S_t(H_t)-Rm_t-\Omega_t]_+.
\]
We have $0\le z_t\le R x_t$. Any state minimizing $J_t$ has $S_t(i)\le Rm_t+\Omega_t$. Thus, for $0\le s\le R$,
\begin{equation}
 g_t(s)=e^{\lambda s}[z_t-sx_t]_+
 =e^{\lambda s}\max_i[S_t(i)-sJ_t(i)-(R-s)m_t-\Omega_t]_+ .
 \label{eq:profile}
\end{equation}
If the two shared values tie, both sides vanish. Otherwise one state supplies the entire positive part. The maximizer of $J_t$ can be chosen anew at every step.

\begin{lemma}[Translation and record increment]\label{lem:step}
For each $t$ there is a single $p\in[\alpha,\beta]$ such that, with $a=\alpha/p$,
\begin{align}
 \Delta_t&\le\alpha[z_t-(R-1)x_t]_+,\label{eq:delta}\\
 g_{t+1}(s)&\le g_t(s-a)
 -\mathrm{1}_{[R-2,R-1]}(s)e^{\lambda s}\Delta_t,
 \qquad 1\le s\le R .\label{eq:shift}
\end{align}
\end{lemma}

\proof Suppress $t$ and use primes for updated quantities. In an arbitrary new state $i$, let $q$ be the largest available probability of going to $H_t$, and $l$ the largest immediate loss. Nonnegativity and the two diameters give
\begin{align*}
 S'_i&\le Rm+\Omega+l+qz,\\
 J'_i&\ge m+\max\{qx,l+(q-\alpha)_+x\},\\
 m'&\ge m+(q-\beta)_+x .
\end{align*}
The loss-maximizing row reaches $H_t$ with probability at least $(q-\alpha)_+$. Every other row at that date, including rows at the other state, reaches it with probability at least $(q-\beta)_+$. This is where the two restrictions enter separately.

Use the first lower bound on $J'_i-m$ with weight $s-1$ and the second with weight one. For $1\le s\le R$ the centered expression before subtracting the new increment satisfies
\begin{align}
 F_i(s)&:=S'_i-sJ'_i-(R-s)m'-\Omega \notag\\
 &\le q(z-sx)+\min(q,\alpha)x-(R-s)(q-\beta)_+x .\label{eq:q}
\end{align}
Clip $q$ to the interval $[\alpha,\beta]$ and call the result $p$. If $q<\alpha$, the bound is $q(z-(s-1)x)$, at most $\alpha[z-(s-1)x]_+$. When $q>\beta$, replacing $q$ by $\beta$ in the right side of \eqref{eq:q} removes $(q-\beta)(z-Rx)\le0$. For $q$ inside the interval no replacement is needed. In all three cases,
\[
 F_i(s)\le p[z-(s-a)x]_+,\qquad a=\alpha/p .
\]
At $s=R$, use $z-Rx\le0$ and $p\ge\alpha$ to see that the right side is at most $\alpha[z-(R-1)x]_+$. Maximizing over $i$ and taking the positive part gives \eqref{eq:delta}.

Now choose $i=H_{t+1}$. This fixes $q,p,a$ for the entire interval. By \eqref{eq:profile}, $g_{t+1}(s)=e^{\lambda s}[F_i(s)-\Delta_t]_+$. On $[R-2,R-1]$ we have
\[
 p[z-(s-a)x]_+\ge \alpha[z-(R-1)x]_+\ge\Delta_t .
\]
Here we may subtract the full increment before taking the positive part. Elsewhere we may discard it. Multiplying by $e^{\lambda s}$ and using \eqref{eq:rate} proves \eqref{eq:shift}.\done

\subsection{A bounded integral and its first moment}
Write $\operatorname{sp}(f)=\max f-\min f$. The difference of two row expectations is at most their total variation times the span. Hence $\operatorname{sp}(S_{t+1})\le1+\beta\operatorname{sp}(S_t)$. Since a state minimizing $J_t$ has split value at most $Rm_t+\Omega_t$, we have $z_t\le\operatorname{sp}(S_t)\le1/(1-\beta)$. This bounds $g_t(s)$ on $[0,1]$ by $B=e^\lambda/(1-\beta)$. The translation in \eqref{eq:shift} and induction give the same bound on $[0,R]$.

Bounding the integral by $RB$ would lose the desired improvement. The form of \eqref{eq:profile} gives a bound independent of $R$. For $x_t>0$ put $b=z_t/x_t\le R$. If $b\le 1/\lambda$, integrate the uniform bound over $[0,b]$. Otherwise $g_t(b-1/\lambda)=x_t e^{\lambda b-1}/\lambda\le B$, and
\[
 \int_0^R g_t(s)\,ds
 =x_t e^{\lambda b}\int_0^b u e^{-\lambda u}\,du
 \le \frac{x_t e^{\lambda b}}{\lambda^2}
 \le \frac{eB}{\lambda}.
\]
The last bound holds also for the short interval and the zero profile.

Put $M_t=\int_0^R s g_t(s)\,ds$. The part of $M_{t+1}$ below one costs at most $B/2$. Above one, substitute $u=s-a$ in \eqref{eq:shift}. The interval $[1-a,R-a]$ lies in $[0,R]$. The penalty interval has length one. Therefore
\[
 M_{t+1}\le M_t+B/2+eB/\lambda
                  -(R-2)e^{\lambda(R-2)}\Delta_t .
\]
Since $M_0=\Omega_0=0$ and $M_T\ge0$, summing gives
\begin{equation}
 \frac{\Omega_T}{T}
 \le 2 e^{2\lambda} B(1/2+e/\lambda)\frac{\eta^R}{R},
 \qquad R\ge4 .\label{eq:upper}
\end{equation}
This proves the normalized upper bound. For $J_T(i)\ge j_0$ we have $S_T(i)/J_T(i)\le R+\Omega_T/j_0$. Taking $R=(\ln T-\ln\ln T)/\lambda$ for sufficiently large $T$ leaves a bounded remainder in \eqref{eq:upper}, since $T\eta^R=\ln T$. This completes the proof of Theorem~\ref{th:two}.\done

\section{How a third state changes the answer}

With two states, one state supplies a reference level and at most one other state contributes to \eqref{eq:profile}. With three states, two distinct continuations can coexist above that reference. One can keep a high shared value while the other accumulates loss. The following construction puts this distinction to use without changing the state labels between cycles.

\begin{theorem}\label{th:region}
Let $0<\alpha<\beta<1$, $r=\alpha/\beta$ and $L=\ln(1/\beta)$. For any positive integer $d$, set
\[
 w_d=1-(1-r)^d,\quad u_d=\beta^d w_d,\quad v_d=dr\beta^d,
 \qquad c_{3,d}=\frac{dr}{w_d(dL-\ln w_d)} .
\]
Then
\begin{align}
 D_3(T)&\ge c_{3,d}(\ln T-\ln\ln T)-O_{\alpha,\beta,d,j_0}(1),\label{eq:d3}\\
 \liminf_{R\to\infty} A_3(R)^{1/R}&\ge u_d^{u_d/v_d}.\label{eq:a3}
\end{align}
In particular, write $c_2=1/\lambda$. Whenever
\begin{equation}
 L<U(r):=\frac{(2-r)\ln(2-r)-r\ln r}{2(1-r)},\label{eq:region}
\end{equation}
some finite $d$ has $c_{3,d}>c_2$. Consequently $\liminf D_3(T)/\ln T>\lim D_2(T)/\ln T$ on this region. It includes every unequal pair with $\beta\ge1/2$.
\end{theorem}

\subsection{Building one cycle}
There are two active states $A,B$ and an inactive state $C$. The latter has zero loss and sends all mass to itself throughout a block. The terminal date pays one at $A$ and zero elsewhere, and sends all mass to $C$. A cycle starts in the backward calculation with continuation values $(J,S)=(H,Z)$ at $A$ and zero at $B,C$. In the first cycle $H=Z=1$.

Fix $d$. At backward step $j+1$, for $j=0,\ldots,d-1$, let $h_j=\alpha\beta^j H$. In Table~\ref{tab:menus}, the last column of a probability row is implicit. Its mass is $1-P(A)-P(B)$ at $C$.
\begin{table}[!ht]
\centering
\caption{The two menus used in each cycle. Each row of the table is one feasible pair.}\label{tab:menus}
\begin{tabular*}{.85\linewidth}{@{\extracolsep{\fill}}llccc@{}}
\toprule
Menu & Choice & Loss & $P(A)$ & $P(B)$\\
\midrule
I & Preserve & 0 & $\beta$ & 0\\
I & Collect & $h_j$ & $\beta-\alpha$ & 0\\
\addlinespace
II & Preserve & 0 & $\alpha$ & $\beta-\alpha$\\
II & Collect & $h_j$ & 0 & $\beta-\alpha$\\
\bottomrule
\end{tabular*}
\end{table}

Use menu I at $A$ and menu II at $B$ for the first $d-1$ steps. On the final step give menu II to $A$ and send $B$ to $C$ with zero loss. Thus each cycle starts the next one in the required configuration. Every row places at least $1-\beta$ on $C$. The two choices within a menu differ by moving mass $\alpha$ from $A$ to $C$. The loss cap holds because $0<H\le1$ throughout.

After $j$ ordinary steps, put $u_j=\beta^j-(\beta-\alpha)^j$ and $v_j=j\alpha\beta^{j-1}$, taking $v_0=0$. The values are
\[
 \begin{array}{c|cc}
       &J&S\\ \hline
 A&\beta^j H&\beta^j Z+v_jH\\
 B&u_j H&u_j Z+v_jH .
 \end{array}
\]
Indeed, every collection reduces shared continuation by exactly $\alpha\beta^j H=h_j$, so the shared choices tie. In the split calculation the preserving row maximizes continuation. For menu II the coefficient of $Z$ becomes $\alpha\beta^j+(\beta-\alpha)u_j=u_{j+1}$. The coefficient of $H$ becomes $\beta v_j+\alpha\beta^j=v_{j+1}$. Menu I gives the first line in the same way. This proves the displayed values by induction. On the last step the second line becomes the value at $A$ and the other states have zero value.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,box/.style={draw=ink!40,fill=white,minimum height=.8cm,minimum width=2.48cm,align=center,rounded corners=2pt}]
\fill[ink!4,rounded corners] (0,0) rectangle (6.32,3.75);
\fill[light,rounded corners] (6.54,0) rectangle (13.26,3.75);
\node[font=\small\bfseries,ink] at (3.16,3.35){Two states};
\node[font=\small\bfseries,sea] at (9.9,3.35){Three states};
\node[box] (a) at (1.58,2.28) {Live\\$(H,Z)$};
\node[box] (b) at (4.74,2.28) {Live\\$(H/2,Z/2+H/4)$};
\draw[->,thick,ink] (a)--(b);
\node[box] (d) at (8.14,2.28) {A\\$(H,Z)$};
\node[box] (e) at (11.54,2.28) {A\\$(H/2,Z/2+H/4)$};
\node[box] (f) at (8.14,1.18) {B\\$(0,0)$};
\node[box] (g) at (11.54,1.18) {B\\$(H/4,(Z+H)/4)$};
\draw[->,thick,sea] (d)--(e);
\draw[->,thick,sea] (d.east)--(g.west);
\draw[->,ink!55] (f)--(g);
\node[align=center,ink] at (3.16,1.13) {One positive value remains\\above the reference.};
\node[ink!85] at (3.16,.35) {Reference stays at $(0,0)$};
\node[sea] at (9.9,.35) {C stays at $(0,0)$};
\end{tikzpicture}
\caption{The first backward update at $(\alpha,\beta)=(1/4,1/2)$. Boxes show $(J,S)$, and arrows show which values enter the calculation. For $H>0$, A gains $1/2$ in its ratio. B carries only half as much shared exposure as A, but gains a full unit over $Z/H$.}\label{fig:mechanism}
\end{figure}
Each cycle therefore maps $(H,Z)$ to $(u_d H,u_d Z+v_d H)$. After $k$ cycles the block length is $1+kd$ and
\[
             J=u_d^k,\qquad S/J=1+k v_d/u_d .
\]
Lemma~\ref{lem:rep} gives \eqref{eq:d3}. For \eqref{eq:a3}, use a single block with $k=\lceil R u_d/v_d\rceil$. Its normalized excess is at least $u_d^k/(1+kd)$. Take $R$th roots. The argument uses two different horizons for the two comparisons, because the single block has vanishing exposure.

\subsection{A sufficient region for strict separation}
The two competing two-state coefficients are
\[
            c_\alpha=\frac1{L+\ln(1/r)},\qquad
            c_\beta=\frac rL,\qquad c_2=\max(c_\alpha,c_\beta).
\]
If $c_\beta\ge c_\alpha$, choose $d$ with $dL\ge1$. For $w=w_d\in(0,1)$,
\[
             -w\ln w<1-w\le dL(1-w).
\]
The strict inequality follows by integrating $w/x<1$ on $(w,1]$. Rearranging gives $c_{3,d}>r/L$. A sufficiently long cycle therefore works whenever the $\beta$ endpoint is optimal.

If $c_\alpha>c_\beta$, choose $d=2$. Since $w_2=r(2-r)$,
\[
 c_{3,2}=\frac{2}{(2-r)(2L-\ln r-\ln(2-r))}.
\]
Comparison with $c_\alpha$ gives exactly \eqref{eq:region}. Finally $U(r)$ is the average of $1+\ln x$ on $[r,2-r]$. The paired average of its values at $1-y$ and $1+y$ is $1+\tfrac12\ln(1-y^2)$, strictly decreasing for $0<y<1$. The average on the shorter symmetric interval is strictly larger than the average $\ln2$ on $[0,2]$. Hence $\beta\ge1/2$ suffices. This proves Theorem~\ref{th:region}.\done

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=10.5cm,y=4.4cm,font=\small]
\fill[light] (0,1) -- (0,.5) -- plot coordinates {(0.000,0.5000000) (0.005,0.4937669) (0.010,0.4892564) (0.015,0.4853831) (0.020,0.4819158) (0.025,0.4787451) (0.030,0.4758066) (0.035,0.4730581) (0.040,0.4704695) (0.045,0.4680187) (0.050,0.4656882) (0.055,0.4634646) (0.060,0.4613366) (0.065,0.4592951) (0.070,0.4573323) (0.075,0.4554416) (0.080,0.4536173) (0.085,0.4518545) (0.090,0.4501488) (0.095,0.4484964) (0.100,0.4468940) (0.105,0.4453384) (0.110,0.4438270) (0.115,0.4423572) (0.120,0.4409268) (0.125,0.4395337) (0.130,0.4381762) (0.135,0.4368524) (0.140,0.4355608) (0.145,0.4342999) (0.150,0.4330684) (0.155,0.4318650) (0.160,0.4306886) (0.165,0.4295380) (0.170,0.4284123) (0.175,0.4273105) (0.180,0.4262318) (0.185,0.4251752) (0.190,0.4241400) (0.195,0.4231255) (0.200,0.4221309) (0.205,0.4211557) (0.210,0.4201991) (0.215,0.4192607) (0.220,0.4183397) (0.225,0.4174358) (0.230,0.4165483) (0.235,0.4156769) (0.240,0.4148211) (0.245,0.4139803) (0.250,0.4131543) (0.255,0.4123426) (0.260,0.4115448) (0.265,0.4107606) (0.270,0.4099897) (0.275,0.4092316) (0.280,0.4084861) (0.285,0.4077529) (0.290,0.4070317) (0.295,0.4063222) (0.300,0.4056241) (0.305,0.4049372) (0.310,0.4042612) (0.315,0.4035959) (0.320,0.4029410) (0.325,0.4022964) (0.330,0.4016618) (0.335,0.4010370) (0.340,0.4004218) (0.345,0.3998161) (0.350,0.3992195) (0.355,0.3986321) (0.360,0.3980535) (0.365,0.3974836) (0.370,0.3969222) (0.375,0.3963693) (0.380,0.3958246) (0.385,0.3952880) (0.390,0.3947593) (0.395,0.3942385) (0.400,0.3937253) (0.405,0.3932197) (0.410,0.3927215) (0.415,0.3922306) (0.420,0.3917469) (0.425,0.3912703) (0.430,0.3908006) (0.435,0.3903378) (0.440,0.3898817) (0.445,0.3894323) (0.450,0.3889894) (0.455,0.3885529) (0.460,0.3881228) (0.465,0.3876990) (0.470,0.3872813) (0.475,0.3868697) (0.480,0.3864641) (0.485,0.3860644) (0.490,0.3856706) (0.495,0.3852826) (0.500,0.3849002) (0.505,0.3845234) (0.510,0.3841522) (0.515,0.3837864) (0.520,0.3834261) (0.525,0.3830711) (0.530,0.3827214) (0.535,0.3823768) (0.540,0.3820374) (0.545,0.3817032) (0.550,0.3813739) (0.555,0.3810496) (0.560,0.3807303) (0.565,0.3804158) (0.570,0.3801061) (0.575,0.3798011) (0.580,0.3795009) (0.585,0.3792054) (0.590,0.3789144) (0.595,0.3786281) (0.600,0.3783462) (0.605,0.3780688) (0.610,0.3777959) (0.615,0.3775273) (0.620,0.3772631) (0.625,0.3770032) (0.630,0.3767476) (0.635,0.3764962) (0.640,0.3762490) (0.645,0.3760060) (0.650,0.3757671) (0.655,0.3755322) (0.660,0.3753015) (0.665,0.3750747) (0.670,0.3748519) (0.675,0.3746331) (0.680,0.3744182) (0.685,0.3742072) (0.690,0.3740001) (0.695,0.3737968) (0.700,0.3735973) (0.705,0.3734017) (0.710,0.3732097) (0.715,0.3730215) (0.720,0.3728370) (0.725,0.3726562) (0.730,0.3724790) (0.735,0.3723055) (0.740,0.3721355) (0.745,0.3719692) (0.750,0.3718064) (0.755,0.3716472) (0.760,0.3714915) (0.765,0.3713393) (0.770,0.3711905) (0.775,0.3710453) (0.780,0.3709035) (0.785,0.3707651) (0.790,0.3706301) (0.795,0.3704986) (0.800,0.3703704) (0.805,0.3702455) (0.810,0.3701241) (0.815,0.3700059) (0.820,0.3698911) (0.825,0.3697796) (0.830,0.3696713) (0.835,0.3695664) (0.840,0.3694647) (0.845,0.3693662) (0.850,0.3692710) (0.855,0.3691791) (0.860,0.3690903) (0.865,0.3690048) (0.870,0.3689224) (0.875,0.3688432) (0.880,0.3687673) (0.885,0.3686944) (0.890,0.3686248) (0.895,0.3685583) (0.900,0.3684949) (0.905,0.3684347) (0.910,0.3683776) (0.915,0.3683237) (0.920,0.3682728) (0.925,0.3682251) (0.930,0.3681804) (0.935,0.3681389) (0.940,0.3681005) (0.945,0.3680651) (0.950,0.3680329) (0.955,0.3680037) (0.960,0.3679776) (0.965,0.3679546) (0.970,0.3679346) (0.975,0.3679178) (0.980,0.3679040) (0.985,0.3678932) (0.990,0.3678856) (0.995,0.3678810) (1.000,0.3678794)} -- (1,1) -- cycle;
\foreach \j/\lab in {0/0,.25/0.25,.5/0.50,.75/0.75,1/1}{
  \draw[ink!20] (0,\j) -- (1,\j);
  \node[left] at (0,\j){\lab};
  \draw[ink!65] (\j,-.012)--(\j,0);
  \node[below] at (\j,-.015){\lab};
}
\draw[ink!75] (0,1) -- (0,0) -- (1,0);
\draw[sea,line width=1.1pt] plot coordinates {(0.000,0.5000000) (0.005,0.4937669) (0.010,0.4892564) (0.015,0.4853831) (0.020,0.4819158) (0.025,0.4787451) (0.030,0.4758066) (0.035,0.4730581) (0.040,0.4704695) (0.045,0.4680187) (0.050,0.4656882) (0.055,0.4634646) (0.060,0.4613366) (0.065,0.4592951) (0.070,0.4573323) (0.075,0.4554416) (0.080,0.4536173) (0.085,0.4518545) (0.090,0.4501488) (0.095,0.4484964) (0.100,0.4468940) (0.105,0.4453384) (0.110,0.4438270) (0.115,0.4423572) (0.120,0.4409268) (0.125,0.4395337) (0.130,0.4381762) (0.135,0.4368524) (0.140,0.4355608) (0.145,0.4342999) (0.150,0.4330684) (0.155,0.4318650) (0.160,0.4306886) (0.165,0.4295380) (0.170,0.4284123) (0.175,0.4273105) (0.180,0.4262318) (0.185,0.4251752) (0.190,0.4241400) (0.195,0.4231255) (0.200,0.4221309) (0.205,0.4211557) (0.210,0.4201991) (0.215,0.4192607) (0.220,0.4183397) (0.225,0.4174358) (0.230,0.4165483) (0.235,0.4156769) (0.240,0.4148211) (0.245,0.4139803) (0.250,0.4131543) (0.255,0.4123426) (0.260,0.4115448) (0.265,0.4107606) (0.270,0.4099897) (0.275,0.4092316) (0.280,0.4084861) (0.285,0.4077529) (0.290,0.4070317) (0.295,0.4063222) (0.300,0.4056241) (0.305,0.4049372) (0.310,0.4042612) (0.315,0.4035959) (0.320,0.4029410) (0.325,0.4022964) (0.330,0.4016618) (0.335,0.4010370) (0.340,0.4004218) (0.345,0.3998161) (0.350,0.3992195) (0.355,0.3986321) (0.360,0.3980535) (0.365,0.3974836) (0.370,0.3969222) (0.375,0.3963693) (0.380,0.3958246) (0.385,0.3952880) (0.390,0.3947593) (0.395,0.3942385) (0.400,0.3937253) (0.405,0.3932197) (0.410,0.3927215) (0.415,0.3922306) (0.420,0.3917469) (0.425,0.3912703) (0.430,0.3908006) (0.435,0.3903378) (0.440,0.3898817) (0.445,0.3894323) (0.450,0.3889894) (0.455,0.3885529) (0.460,0.3881228) (0.465,0.3876990) (0.470,0.3872813) (0.475,0.3868697) (0.480,0.3864641) (0.485,0.3860644) (0.490,0.3856706) (0.495,0.3852826) (0.500,0.3849002) (0.505,0.3845234) (0.510,0.3841522) (0.515,0.3837864) (0.520,0.3834261) (0.525,0.3830711) (0.530,0.3827214) (0.535,0.3823768) (0.540,0.3820374) (0.545,0.3817032) (0.550,0.3813739) (0.555,0.3810496) (0.560,0.3807303) (0.565,0.3804158) (0.570,0.3801061) (0.575,0.3798011) (0.580,0.3795009) (0.585,0.3792054) (0.590,0.3789144) (0.595,0.3786281) (0.600,0.3783462) (0.605,0.3780688) (0.610,0.3777959) (0.615,0.3775273) (0.620,0.3772631) (0.625,0.3770032) (0.630,0.3767476) (0.635,0.3764962) (0.640,0.3762490) (0.645,0.3760060) (0.650,0.3757671) (0.655,0.3755322) (0.660,0.3753015) (0.665,0.3750747) (0.670,0.3748519) (0.675,0.3746331) (0.680,0.3744182) (0.685,0.3742072) (0.690,0.3740001) (0.695,0.3737968) (0.700,0.3735973) (0.705,0.3734017) (0.710,0.3732097) (0.715,0.3730215) (0.720,0.3728370) (0.725,0.3726562) (0.730,0.3724790) (0.735,0.3723055) (0.740,0.3721355) (0.745,0.3719692) (0.750,0.3718064) (0.755,0.3716472) (0.760,0.3714915) (0.765,0.3713393) (0.770,0.3711905) (0.775,0.3710453) (0.780,0.3709035) (0.785,0.3707651) (0.790,0.3706301) (0.795,0.3704986) (0.800,0.3703704) (0.805,0.3702455) (0.810,0.3701241) (0.815,0.3700059) (0.820,0.3698911) (0.825,0.3697796) (0.830,0.3696713) (0.835,0.3695664) (0.840,0.3694647) (0.845,0.3693662) (0.850,0.3692710) (0.855,0.3691791) (0.860,0.3690903) (0.865,0.3690048) (0.870,0.3689224) (0.875,0.3688432) (0.880,0.3687673) (0.885,0.3686944) (0.890,0.3686248) (0.895,0.3685583) (0.900,0.3684949) (0.905,0.3684347) (0.910,0.3683776) (0.915,0.3683237) (0.920,0.3682728) (0.925,0.3682251) (0.930,0.3681804) (0.935,0.3681389) (0.940,0.3681005) (0.945,0.3680651) (0.950,0.3680329) (0.955,0.3680037) (0.960,0.3679776) (0.965,0.3679546) (0.970,0.3679346) (0.975,0.3679178) (0.980,0.3679040) (0.985,0.3678932) (0.990,0.3678856) (0.995,0.3678810) (1.000,0.3678794)};
\draw[ink!55,dashed] (1,0) -- (1,1);
\node[rotate=90] at (-.14,.5){Across all rows, $\beta$};
\node at (.5,-.23){Within-state fraction, $r=\alpha/\beta$};
\node[ink] at (.5,.81){Strict improvement proved};
\node[ink!85] at (.5,.18){Undecided by this bound};
\draw[sea,fill=white] (.5,.5) circle (2.1pt);
\draw[sea] (.506,.51)--(.57,.59) node[right,ink]{$(\alpha,\beta)=(1/4,1/2)$};
\end{tikzpicture}
\caption{A sufficient region for separation. Above the curve, three states achieve a larger leading coefficient than two. The lower region is undecided by this comparison. The vertical line $r=1$ is excluded. At equality of the diameters the companion paper gives the same coefficient for every fixed state budget.}\label{fig:region}
\end{figure}

\subsection{An exact finite comparison}
Take $(\alpha,\beta)=(1/4,1/2)$ and $j_0=1$. Both endpoints give $\eta=1/4$. At $d=2$, $u_2=3/16$ and $v_2=1/4$. The resulting coefficient is $4/[3\ln(16/3)]\simeq0.79651$ versus $1/\ln4\simeq0.72135$. The inequality follows from $4^4>(16/3)^3$. It compares worst-case growth, with no implication for savings in a particular application.

A finite instance can be certified without the loose constant in \eqref{eq:upper}. A separate formal bound, described in Section~\ref{sec:checks}, gives $A_2(R)\le(4/\ln4)4^{-R}$ for these diameters and $R\ge2$. Take $k=30$, $N=\lceil(16/3)^{30}\rceil$ and $T=62N$. The repeated construction gives $J\ge1$ and $S/J=41$. For the same horizon and floor, every two-state model satisfies
\[
 D_2(T)\le40+\frac{4T}{4^{40}\ln4}<40+\frac{3T}{4^{40}}<41.
\]
Here $\ln4>4/3$ follows by integrating $2/(1-x^2)$ from $0$ to $1/3$. The last comparison is integer arithmetic. The horizon exceeds $10^{23}$ dates. This example isolates the mathematical effect of an extra state. It cannot by itself establish when the effect will be visible at short horizons.

\subsection{Can varying cycle lengths do better?}

At the benchmark pair one can rule out an entire class of improvements. Write $a_d=\ln(1/u_d)$ and $b_d=v_d/u_d$. A cycle adds $b_d$ to $Z/H$ and subtracts $a_d$ from $\ln H$. An arbitrary sequence of complete cycles starting from the unit seed therefore satisfies
\[
 \frac{S/J-1}{\ln(1/J)}
   =\frac{\sum_j b_{d_j}}{\sum_j a_{d_j}}
   =\sum_j\frac{a_{d_j}}{\sum_k a_{d_k}}c_{3,d_j}.
\]
Here $J,S$ denote the values at $A$ before the block is replicated. The weights are positive, so mixing lengths cannot beat the best single length in this family.

\begin{lemma}\label{lem:best}
At $(\alpha,\beta)=(1/4,1/2)$, $d=2$ uniquely maximizes $c_{3,d}$ over positive integers.
\end{lemma}
\proof Here $w_d=1-2^{-d}$. Length one gives $1/\ln4$. Length three gives $12/[7\ln(64/7)]$, smaller than $c_{3,2}$ since $(16/3)^9<(64/7)^7$. For $d\ge4$,
\[
 c_{3,d}=\frac{d}{2w_d(d\ln 2-\ln w_d)}
 \le\frac{8}{15\ln2}<\frac4{3\ln(16/3)},
\]
where the last inequality follows from $(16/3)^2<2^5$. The earlier cycle comparison treats length one.\done

This restriction matters when searching for a better construction. Repeating identical copies of such a mixed block with a common reset preserves its ratio. Meeting the floor then requires $T\ge j_0/J$, so the ratio is at most $1+c_{3,2}\ln(T/j_0)$. Length two attains this leading coefficient by Theorem~\ref{th:region}. An improvement must change some feature of the construction, for instance by allowing both active states to retain positive values at cycle boundaries.

\section{A cycle that retains both active values}\label{sec:cycle}
For the rest of this section and the next take $(\alpha,\beta)=(1/4,1/2)$ and $j_0=1$. In the previous construction only one active coordinate survives a full cycle. We now keep both. The second coordinate will be smaller, but it changes how much can be collected on the next pass. Put
\[
 \rho=\sqrt{17},\quad \sigma=(5+\rho)/128,\quad
 \Gamma=(153-\rho)/68,\quad c=\frac{\Gamma}{\ln(1/\sigma)}.
\]
\begin{theorem}\label{th:cycle}
For every nonnegative integer $k$ and integer horizon $T$,
\[
T\ge H_k=(3k+2)\left\lceil\frac{\rho-1}{2\sigma^k}\right\rceil,
\quad\Longrightarrow\quad D_3(T)\ge 1+k\Gamma.
\]
Consequently
\[
\liminf_{T\to\infty}\frac{D_3(T)}{\ln T}\ge
\frac{\Gamma}{\ln(1/\sigma)}\approx 0.82892228.
\]

\end{theorem}
\proof Work in backward recursion order. Subtract the value at state C separately from each evaluation. Call the remaining shared coordinates $x,y$ and the split coordinates $u,v$. Begin a block with a common transition to A and losses $(1,0,0)$. From any pair of constant continuation vectors this produces $(x,y,u,v)=(1,0,1,0)$.

Each menu offers a zero-loss row $p$ and a row $q$ carrying loss $h$. The entries below give probabilities of A and B. The remaining probability goes to C.

\begin{center}
\begin{tabular}{cccc}
\toprule Menu & $p$ & $q$ & $h$\\\midrule
I & $(1/2,0)$ & $(1/4,0)$ & $x/4$\\
II & $(1/4,1/4)$ & $(0,1/4)$ & $x/4$\\
III & $(0,1/4)$ & $(0,0)$ & $y/4$\\\bottomrule
\end{tabular}
\end{center}
The continuation values determine a fixed schedule by backward induction. Each pair differs by $1/4$ in total variation. Every row puts at least half its mass on C, giving the across-state bound. At C use zero loss and stay at C throughout the cycle. In the first step give A and B menus I and II. In each of the next two steps give them II and III.

In each menu the two shared alternatives tie. The split evaluation can take the immediate loss from the second alternative and the continuation from the first. Thus the three menus respectively produce the following pairs of shared and split coordinates,
\[
(x/2,(x+2u)/4),\qquad ((x+y)/4,(x+u+v)/4),\qquad (y/4,(y+v)/4).
\]
These updates preserve $0\le y\le x\le1$ and $u,v\ge0$, so the prescribed losses remain feasible.

Writing $J=(x,y)^\top$ and $S=(u,v)^\top$, one cycle gives
\[
 J'=P_*J,\qquad S'=P_*S+Q_*J,\qquad
 64P_*=\begin{pmatrix}4&2\\1&1\end{pmatrix},\quad
 64Q_*=\begin{pmatrix}9&2\\3&2\end{pmatrix}.
\]
The dominant eigenvalue of $P_*$ is $\sigma$. The off-diagonal coupling $Q_*$ supplies a new contribution each time the same product acts. To track the excess accumulated over a cycle, put
\[
m=2x+(\rho-3)y,\qquad a=2u+(\rho-3)v+(2-14\rho/17)y.
\]
Substitution in the three steps gives $m'=\sigma m$ and $a'=\sigma(a+\Gamma m)$. Thus $a/m$ rises by exactly $\Gamma$ per cycle. After $k$ cycles, $m=2\sigma^k$ and $a=(1+k\Gamma)m$. End the block with a common zero-loss row $(2,\rho-3,0)/(\rho-1)$. Since $2-14\rho/17<0$, the split increment is at least $a/(\rho-1)$, while the shared increment equals $m/(\rho-1)$. The final row makes both vectors constant across states.

This last property addresses the exposure constraint. A single long block has exponentially small shared loss. Repeating the block adds the same increments to the two constant vectors each time. The ceiling in $H_k$ therefore suffices to reach shared loss one without reducing the ratio. Zero-loss dates with a common transition preserve both constants, proving the finite claim.

For any sufficiently large $T$, choose the largest $k$ with $H_k\le T$. Then $k\to\infty$ and
\[
T<H_{k+1}\le 3(3k+5)(1/\sigma)^{k+1}.
\]
Taking logarithms gives $\ln T\le k\ln(1/\sigma)+O(\ln k)$. Dividing $1+k\Gamma$ by this upper bound proves the assertion. \done

The coefficient is approximately 14.91 percent above the two-state benchmark $1/\ln4$. This comparison concerns asymptotic growth. For example, the construction guarantees a ratio of at least 5.3787 at 2,464 dates. It does not establish that this is the best three-state schedule at that horizon or that a shorter schedule cannot do as well.

\subsection{An exact finite separation}
The limit argument need not give the shortest witness. Read the block directly at A after 13 cycles and use the next seed's common row to read A again. With the common denominator $64^{13}$, the two numerators at A are $X=319801226$ and $U=9443034398$, obtained by iterating the displayed matrices from the seed. Thus $N=\lceil64^{13}/X\rceil=945060338523085$ repetitions of 40 dates give $T=37{,}802{,}413{,}540{,}923{,}400$ and $J_T(A)\ge1$. By \eqref{eq:external} below with $R=29$ and $\ln4>4/3$,
\[
 D_2(T)\le29+\frac{4T}{4^{29}\ln4}<29+\frac{3T}{4^{29}}<29.4
 <29.52< U/X\le D_3(T).
\]
This comparison saves the extra readout date and uses a smaller horizon than the earlier example. Both horizons are large because the exposure floor requires many repetitions of a block with exponentially small shared value.
\section{Sharpness under common resets}
The cycle in the lower bound repeatedly separates the two active states while preserving a common reference value at the third. Can a different schedule of these separations perform better? Within the following class, the answer is no. The essential restriction is that each active date retains an absorbing reference state. At a reset the reference may change, but every state must use the same continuation distribution.

In backward order, each block begins with a common row and state losses $(s_A,s_B,0)$ in the unit cube. It then uses any finite sequence of dates at which C stays at C with zero loss. Active menus are finite and nonempty. The loss cap is one, the within-menu total variation diameter is at most $1/4$ and the diameter across all rows of a date is at most $1/2$. Between blocks the next seed row may use any distribution on the three states. A terminal common readout with zero loss and any subsequent zero-loss common padding are allowed. Let $D^{\rm blk}_3(T)$ denote the supremum of $S_T/J_T$ in this class at a selected state with $J_T\ge1$.

\begin{theorem}\label{th:sharp} With $c=(153-\sqrt{17})/[68\ln(80-16\sqrt{17})]$, any such model with $m$ blocks satisfies
\[
S_T/J_T \le c\ln m + K,\qquad K=\kappa+2c\ln 2 <4.0241.
\]
Here $\kappa$ is the finite maximum defined below. In particular,
\[
D^{\rm blk}_3(T)=c(\ln T-\ln\ln T)+O(1)\qquad(T\to\infty).
\]
For every integer $T>1$ the remainder on the upper side is at most $6.0241$.
\end{theorem}
The length argument below uses the block structure. Section~\ref{sec:unrestricted} shows which parts of the proof survive without it.

\subsection{Removing the loss slack}

\proof Subtract each evaluation's value at C after the seed. During active dates the two residual vectors $J,S$ have zero third coordinate. Each active transition $p=(a,b,1-a-b)$ has $a+b\le 1/2$ by comparison with C. Thus $J_i\le 2$ by induction. Nonnegativity also gives $J_i=0\Rightarrow S_i=0$ by induction, since a zero maximum forces every action to have zero loss and to transition only to zero shared values.

In each row choose $p$ maximizing continuation under $S$ and $q$ maximizing immediate loss. Write $\epsilon=J'_i-pJ\ge0$. The shared evaluation can use the action associated with $q$, so
\[
J'_i=pJ+\epsilon,\qquad S'_i\le pS+\delta(p,J)+\epsilon.
\]
When $J_A\ge J_B$, the maximum possible advantage $(p-q)J$ is
\[
\delta(p,J)=\min(a,1/4)(J_A-J_B)+\min(a+b,1/4)J_B.
\]
Indeed the mass removed from A and the total removed from A and B cannot exceed the respective minima. Moving up to one quarter to C, taking from A first, attains both. Reverse the labels for the other ordering. Denote the two updates before adding slack by $\hat J,\hat S$. In particular $\hat J_i\le1$, a stronger bound than $J'_i\le2$.

\subsection{A finite family of logarithmic inequalities}

Take $v\ge0$ with $v_A+v_B=1$ and a signed vector $u$ with $u_i=0$ whenever $v_i=0$. We call $(v,u)$ an atom. Suppressing transposes in scalar products, put $z=vJ$ and $w=vS+uJ$. Impose the inequalities
\[
 w\le B_K(z):=Kz-cz\ln z,\qquad 0\ln 0=0
\]
for all 26 atoms in the accompanying certificate. The two coordinate atoms have $u=0$, so these inequalities include the desired statewise bounds. Unlike the exponential form, this description directly handles zero mass without dividing. The tangent inequality
\[
B_K(z)\le [K-c(1+\ln t)]z+ct\qquad(t>0)
\]
follows from $\ln(t/z)\le t/z-1$ for positive $z$ and extends to zero. Equality holds at $t=z>0$. Hence the region below the graph is convex.

For fixed ordered input, each row map $(pJ,pS+\delta)$ is affine on the cells cut out by $a=1/4$ and $a+b=1/4$. It suffices by convexity to check pairs of the six vertices listed below. The table gives four times the active probabilities and four times the coefficients of $\delta$ acting on $J$. The three cells have vertices $(O,h,l)$, $(h,H,M)$ and $(h,M,L,l)$, respectively.
\[
\begin{array}{c|cccccc}
 &O&h&l&H&M&L\\\hline
4p &(0,0)&(1,0)&(0,1)&(2,0)&(1,1)&(0,2)\\
4\delta\text{ coefficients}&(0,0)&(1,0)&(0,1)&(1,0)&(1,0)&(0,1)
\end{array}
\]
For a word of two letters let $P,D$ have the indicated probability and advantage rows, divided by four. The output is $(PJ,PS+DJ)$. For each atom put $v'=P^\top v$, $u'=D^\top v+P^\top u$. If $s=\sum v'=0$, both pulled-back vectors vanish. Otherwise the required inequality is the same one for the normalized atom
\[
\tilde v=v'/s,\qquad\tilde u=u'/s+c\ln(s)\tilde v .
\]
The case of reversed inputs follows by interchanging the input columns and using symmetry of the family.

\subsection{Constructing the certificate}
Write $\mathcal P_{ij}$ for the preceding pullback including normalization for the word $ij$. The shift by $c\ln s$ follows by dividing $B_K(sz)$ by $s$ and moving the scale term to the left. A cycle with no loss of efficiency suggests a pullback returning to its starting atom. To find one, solve
\[
 P_*^\top v_0=\sigma v_0,\qquad
 Q_*^\top v_0+P_*^\top u_0=\sigma(u_0+\Gamma v_0).
\]
Indeed, the cumulative logarithmic correction is $c\ln\sigma=-\Gamma$. Adding a multiple of $v_0$ to $u_0$ leaves the system unchanged. Choose $t=-7/64$ and set
\[
 v_0=\tfrac18(1+\rho,7-\rho)^\top,\quad
 u_{0,A}=t v_{0,A}-\tfrac1{16}+\tfrac{23\rho}{272},\quad
 u_{0,B}=t-u_{0,A}.
\]
Substitution using $\rho^2=17$ verifies both equations. Define $F=\mathcal P_{ML}$, $G=\mathcal P_{Ml}$, $p_0=(v_0,u_0)$, $p_2=Gp_0$, $p_1=Gp_2$. The successive scales are $(9+\rho)/32$, $(7+\rho)/32$ and $1/2$, so $\mathcal P_{HM}p_1=p_0$. Include the following atoms and their simultaneous coordinate swaps in $v$ and $u$,
\[
 e_A,\ p_0,p_1,p_2,\ Fp_0,Fp_1,Fp_2,\ Gp_1,\
 F^2p_0,F^2p_1,F^2p_2,\ F^3p_0,F^3p_2 .
\]
Here $e_A$ has $v=(1,0)^\top$ and $u=0$. Closing the cycle alone would only handle its three prescribed steps. The extra atoms cover departures that move mass toward a coordinate boundary.

\subsection{Why two different weights are needed}
For two bracketing atoms write $\tilde v=\theta v_1+(1-\theta)v_2$. For $0<\theta<1$ choose $0<l<1$. For $(d,b)=(\theta,l)$ and $(1-\theta,1-l)$ apply the tangent bound at $tb/d$ to the corresponding atom. Multiplying by $d$ and subtracting $cd\ln(d/b)z$ gives an affine upper bound with slope $K-c(1+\ln t)$ and intercept $ctb$. Adding the two bounds and taking $t=\tilde vJ$ proves dominance whenever
\[
\tilde u\le \sum_{j=1}^2 d_j[u_j-c\ln(d_j/b_j)v_j]
\]
componentwise. At zero mass both weighted input masses vanish, giving the same conclusion directly. The first weight is fixed by matching $v$. The second redistributes the intercept between the two tangents. Taking $l=\theta$ would erase the logarithmic term and can fail. For a single dominating atom one checks equal $v$ and componentwise domination of $\tilde u$ directly.

\topic{Finite verification.} For each atom and each ordered pair except $OO$, compute the pullback. Test zero mass, equality and single-atom domination first. For the other cases enumerate bracketing pairs and reduced fractions $l$ of denominator at most 50 until both coordinates have positive slack. This gives $26(36-1)=910$ cases. Lean verifies the transition inequalities by integer bounds and exact algebra. The separate interval calculation also checks all 444 strict mixtures. The remaining 466 cases are 432 coordinate comparisons, 24 identities and 10 zero pullbacks. The omitted all-zero row pair is immediate. Allowing all bracketing pairs but forcing $l=\theta$ fails in 50 of the 444 mixture cases. For example, on atom 24 under $ML$ the best smaller-coordinate margin is below $-0.01038$, while the archived choice $l=14/25$ gives a margin above $0.00158$.

\topic{Seed and axis checks.} At a seed, $J=S$. For the coordinate atoms $K=1$ suffices since $z\le1$. For the other atoms one checks $1+u_i/v_i+c\ln v_i\le1$ at single-coordinate seeds and $1+u_A+u_B\le1$ at the all-ones seed. The zero seed is immediate. Convexity fills the square. Thus $K=1$ suffices throughout any block with zero slack.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=0.341cm,y=.317cm,font=\scriptsize]
\node[rotate=65,anchor=west] at (0.45,13.25){$Oh$};
\fill[ink!15] (0,12) rectangle ++(.90,.89);
\fill[sea!45] (0,11) rectangle ++(.90,.89);
\fill[sea!45] (0,10) rectangle ++(.90,.89);
\fill[sea!45] (0,9) rectangle ++(.90,.89);
\fill[sea!45] (0,8) rectangle ++(.90,.89);
\fill[sea!45] (0,7) rectangle ++(.90,.89);
\fill[sea!45] (0,6) rectangle ++(.90,.89);
\fill[sea!45] (0,5) rectangle ++(.90,.89);
\fill[sea!45] (0,4) rectangle ++(.90,.89);
\fill[sea!45] (0,3) rectangle ++(.90,.89);
\fill[sea!45] (0,2) rectangle ++(.90,.89);
\fill[sea!45] (0,1) rectangle ++(.90,.89);
\fill[sea!45] (0,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (1.45,13.25){$Ol$};
\fill[ink!15] (1,12) rectangle ++(.90,.89);
\fill[sea!45] (1,11) rectangle ++(.90,.89);
\fill[sea!45] (1,10) rectangle ++(.90,.89);
\fill[sea!45] (1,9) rectangle ++(.90,.89);
\fill[sea!45] (1,8) rectangle ++(.90,.89);
\fill[sea!45] (1,7) rectangle ++(.90,.89);
\fill[sea!45] (1,6) rectangle ++(.90,.89);
\fill[sea!45] (1,5) rectangle ++(.90,.89);
\fill[sea!45] (1,4) rectangle ++(.90,.89);
\fill[sea!45] (1,3) rectangle ++(.90,.89);
\fill[sea!45] (1,2) rectangle ++(.90,.89);
\fill[sea!45] (1,1) rectangle ++(.90,.89);
\fill[sea!45] (1,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (2.45,13.25){$OH$};
\fill[ink!15] (2,12) rectangle ++(.90,.89);
\fill[sea!45] (2,11) rectangle ++(.90,.89);
\fill[sea!45] (2,10) rectangle ++(.90,.89);
\fill[sea!45] (2,9) rectangle ++(.90,.89);
\fill[sea!45] (2,8) rectangle ++(.90,.89);
\fill[sea!45] (2,7) rectangle ++(.90,.89);
\fill[sea!45] (2,6) rectangle ++(.90,.89);
\fill[sea!45] (2,5) rectangle ++(.90,.89);
\fill[sea!45] (2,4) rectangle ++(.90,.89);
\fill[sea!45] (2,3) rectangle ++(.90,.89);
\fill[sea!45] (2,2) rectangle ++(.90,.89);
\fill[sea!45] (2,1) rectangle ++(.90,.89);
\fill[sea!45] (2,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (3.45,13.25){$OM$};
\fill[ink!15] (3,12) rectangle ++(.90,.89);
\fill[ink] (3,11) rectangle ++(.90,.89);
\fill[ink] (3,10) rectangle ++(.90,.89);
\fill[ink] (3,9) rectangle ++(.90,.89);
\fill[ink] (3,8) rectangle ++(.90,.89);
\fill[ink] (3,7) rectangle ++(.90,.89);
\fill[ink] (3,6) rectangle ++(.90,.89);
\fill[ink] (3,5) rectangle ++(.90,.89);
\fill[ink] (3,4) rectangle ++(.90,.89);
\fill[ink] (3,3) rectangle ++(.90,.89);
\fill[ink] (3,2) rectangle ++(.90,.89);
\fill[ink] (3,1) rectangle ++(.90,.89);
\fill[ink] (3,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (4.45,13.25){$OL$};
\fill[ink!15] (4,12) rectangle ++(.90,.89);
\fill[sea!45] (4,11) rectangle ++(.90,.89);
\fill[sea!45] (4,10) rectangle ++(.90,.89);
\fill[sea!45] (4,9) rectangle ++(.90,.89);
\fill[sea!45] (4,8) rectangle ++(.90,.89);
\fill[sea!45] (4,7) rectangle ++(.90,.89);
\fill[sea!45] (4,6) rectangle ++(.90,.89);
\fill[sea!45] (4,5) rectangle ++(.90,.89);
\fill[sea!45] (4,4) rectangle ++(.90,.89);
\fill[sea!45] (4,3) rectangle ++(.90,.89);
\fill[sea!45] (4,2) rectangle ++(.90,.89);
\fill[sea!45] (4,1) rectangle ++(.90,.89);
\fill[sea!45] (4,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (5.45,13.25){$hO$};
\fill[sea!45] (5,12) rectangle ++(.90,.89);
\fill[sea!45] (5,11) rectangle ++(.90,.89);
\fill[sea!45] (5,10) rectangle ++(.90,.89);
\fill[sea!45] (5,9) rectangle ++(.90,.89);
\fill[sea!45] (5,8) rectangle ++(.90,.89);
\fill[sea!45] (5,7) rectangle ++(.90,.89);
\fill[sea!45] (5,6) rectangle ++(.90,.89);
\fill[sea!45] (5,5) rectangle ++(.90,.89);
\fill[sea!45] (5,4) rectangle ++(.90,.89);
\fill[sea!45] (5,3) rectangle ++(.90,.89);
\fill[sea!45] (5,2) rectangle ++(.90,.89);
\fill[sea!45] (5,1) rectangle ++(.90,.89);
\fill[sea!45] (5,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (6.45,13.25){$hh$};
\fill[sea!45] (6,12) rectangle ++(.90,.89);
\fill[sea!45] (6,11) rectangle ++(.90,.89);
\fill[sea!45] (6,10) rectangle ++(.90,.89);
\fill[sea!45] (6,9) rectangle ++(.90,.89);
\fill[sea!45] (6,8) rectangle ++(.90,.89);
\fill[sea!45] (6,7) rectangle ++(.90,.89);
\fill[sea!45] (6,6) rectangle ++(.90,.89);
\fill[sea!45] (6,5) rectangle ++(.90,.89);
\fill[sea!45] (6,4) rectangle ++(.90,.89);
\fill[sea!45] (6,3) rectangle ++(.90,.89);
\fill[sea!45] (6,2) rectangle ++(.90,.89);
\fill[sea!45] (6,1) rectangle ++(.90,.89);
\fill[sea!45] (6,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (7.45,13.25){$hl$};
\fill[sea!45] (7,12) rectangle ++(.90,.89);
\fill[ink] (7,11) rectangle ++(.90,.89);
\fill[ink] (7,10) rectangle ++(.90,.89);
\fill[ink] (7,9) rectangle ++(.90,.89);
\fill[ink] (7,8) rectangle ++(.90,.89);
\fill[ink] (7,7) rectangle ++(.90,.89);
\fill[ink] (7,6) rectangle ++(.90,.89);
\fill[ink] (7,5) rectangle ++(.90,.89);
\fill[ink] (7,4) rectangle ++(.90,.89);
\fill[ink] (7,3) rectangle ++(.90,.89);
\fill[ink] (7,2) rectangle ++(.90,.89);
\fill[ink] (7,1) rectangle ++(.90,.89);
\fill[ink] (7,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (8.45,13.25){$hH$};
\fill[sea!45] (8,12) rectangle ++(.90,.89);
\fill[sea!45] (8,11) rectangle ++(.90,.89);
\fill[sea!45] (8,10) rectangle ++(.90,.89);
\fill[sea!45] (8,9) rectangle ++(.90,.89);
\fill[sea!45] (8,8) rectangle ++(.90,.89);
\fill[sea!45] (8,7) rectangle ++(.90,.89);
\fill[sea!45] (8,6) rectangle ++(.90,.89);
\fill[sea!45] (8,5) rectangle ++(.90,.89);
\fill[sea!45] (8,4) rectangle ++(.90,.89);
\fill[sea!45] (8,3) rectangle ++(.90,.89);
\fill[sea!45] (8,2) rectangle ++(.90,.89);
\fill[sea!45] (8,1) rectangle ++(.90,.89);
\fill[sea!45] (8,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (9.45,13.25){$hM$};
\fill[sea!45] (9,12) rectangle ++(.90,.89);
\fill[ink] (9,11) rectangle ++(.90,.89);
\fill[ink] (9,10) rectangle ++(.90,.89);
\fill[ink] (9,9) rectangle ++(.90,.89);
\fill[ink] (9,8) rectangle ++(.90,.89);
\fill[ink] (9,7) rectangle ++(.90,.89);
\fill[ink] (9,6) rectangle ++(.90,.89);
\fill[ink] (9,5) rectangle ++(.90,.89);
\fill[ink] (9,4) rectangle ++(.90,.89);
\fill[ink] (9,3) rectangle ++(.90,.89);
\fill[ink] (9,2) rectangle ++(.90,.89);
\fill[ink] (9,1) rectangle ++(.90,.89);
\fill[ink] (9,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (10.45,13.25){$hL$};
\fill[sea!45] (10,12) rectangle ++(.90,.89);
\fill[ink] (10,11) rectangle ++(.90,.89);
\fill[ink] (10,10) rectangle ++(.90,.89);
\fill[ink] (10,9) rectangle ++(.90,.89);
\fill[ink] (10,8) rectangle ++(.90,.89);
\fill[ink] (10,7) rectangle ++(.90,.89);
\fill[ink] (10,6) rectangle ++(.90,.89);
\fill[ink] (10,5) rectangle ++(.90,.89);
\fill[ink] (10,4) rectangle ++(.90,.89);
\fill[ink] (10,3) rectangle ++(.90,.89);
\fill[ink] (10,2) rectangle ++(.90,.89);
\fill[ink] (10,1) rectangle ++(.90,.89);
\fill[ink] (10,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (11.45,13.25){$lO$};
\fill[sea!45] (11,12) rectangle ++(.90,.89);
\fill[sea!45] (11,11) rectangle ++(.90,.89);
\fill[sea!45] (11,10) rectangle ++(.90,.89);
\fill[sea!45] (11,9) rectangle ++(.90,.89);
\fill[sea!45] (11,8) rectangle ++(.90,.89);
\fill[sea!45] (11,7) rectangle ++(.90,.89);
\fill[sea!45] (11,6) rectangle ++(.90,.89);
\fill[sea!45] (11,5) rectangle ++(.90,.89);
\fill[sea!45] (11,4) rectangle ++(.90,.89);
\fill[sea!45] (11,3) rectangle ++(.90,.89);
\fill[sea!45] (11,2) rectangle ++(.90,.89);
\fill[sea!45] (11,1) rectangle ++(.90,.89);
\fill[sea!45] (11,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (12.45,13.25){$lh$};
\fill[sea!45] (12,12) rectangle ++(.90,.89);
\fill[ink] (12,11) rectangle ++(.90,.89);
\fill[ink] (12,10) rectangle ++(.90,.89);
\fill[ink] (12,9) rectangle ++(.90,.89);
\fill[ink] (12,8) rectangle ++(.90,.89);
\fill[ink] (12,7) rectangle ++(.90,.89);
\fill[ink] (12,6) rectangle ++(.90,.89);
\fill[ink] (12,5) rectangle ++(.90,.89);
\fill[ink] (12,4) rectangle ++(.90,.89);
\fill[ink] (12,3) rectangle ++(.90,.89);
\fill[ink] (12,2) rectangle ++(.90,.89);
\fill[ink] (12,1) rectangle ++(.90,.89);
\fill[ink] (12,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (13.45,13.25){$ll$};
\fill[sea!45] (13,12) rectangle ++(.90,.89);
\fill[sea!45] (13,11) rectangle ++(.90,.89);
\fill[sea!45] (13,10) rectangle ++(.90,.89);
\fill[sea!45] (13,9) rectangle ++(.90,.89);
\fill[sea!45] (13,8) rectangle ++(.90,.89);
\fill[sea!45] (13,7) rectangle ++(.90,.89);
\fill[sea!45] (13,6) rectangle ++(.90,.89);
\fill[sea!45] (13,5) rectangle ++(.90,.89);
\fill[sea!45] (13,4) rectangle ++(.90,.89);
\fill[sea!45] (13,3) rectangle ++(.90,.89);
\fill[sea!45] (13,2) rectangle ++(.90,.89);
\fill[sea!45] (13,1) rectangle ++(.90,.89);
\fill[sea!45] (13,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (14.45,13.25){$lH$};
\fill[sea!45] (14,12) rectangle ++(.90,.89);
\fill[ink] (14,11) rectangle ++(.90,.89);
\fill[ink] (14,10) rectangle ++(.90,.89);
\fill[ink] (14,9) rectangle ++(.90,.89);
\fill[ink] (14,8) rectangle ++(.90,.89);
\fill[ink] (14,7) rectangle ++(.90,.89);
\fill[ink] (14,6) rectangle ++(.90,.89);
\fill[ink] (14,5) rectangle ++(.90,.89);
\fill[ink] (14,4) rectangle ++(.90,.89);
\fill[ink] (14,3) rectangle ++(.90,.89);
\fill[ink] (14,2) rectangle ++(.90,.89);
\fill[ink] (14,1) rectangle ++(.90,.89);
\fill[ink] (14,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (15.45,13.25){$lM$};
\fill[sea!45] (15,12) rectangle ++(.90,.89);
\fill[ink] (15,11) rectangle ++(.90,.89);
\fill[ink] (15,10) rectangle ++(.90,.89);
\fill[ink] (15,9) rectangle ++(.90,.89);
\fill[ink] (15,8) rectangle ++(.90,.89);
\fill[ink] (15,7) rectangle ++(.90,.89);
\fill[ink] (15,6) rectangle ++(.90,.89);
\fill[ink] (15,5) rectangle ++(.90,.89);
\fill[ink] (15,4) rectangle ++(.90,.89);
\fill[ink] (15,3) rectangle ++(.90,.89);
\fill[ink] (15,2) rectangle ++(.90,.89);
\fill[ink] (15,1) rectangle ++(.90,.89);
\fill[ink] (15,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (16.45,13.25){$lL$};
\fill[sea!45] (16,12) rectangle ++(.90,.89);
\fill[sea!45] (16,11) rectangle ++(.90,.89);
\fill[sea!45] (16,10) rectangle ++(.90,.89);
\fill[sea!45] (16,9) rectangle ++(.90,.89);
\fill[sea!45] (16,8) rectangle ++(.90,.89);
\fill[sea!45] (16,7) rectangle ++(.90,.89);
\fill[sea!45] (16,6) rectangle ++(.90,.89);
\fill[sea!45] (16,5) rectangle ++(.90,.89);
\fill[sea!45] (16,4) rectangle ++(.90,.89);
\fill[sea!45] (16,3) rectangle ++(.90,.89);
\fill[sea!45] (16,2) rectangle ++(.90,.89);
\fill[sea!45] (16,1) rectangle ++(.90,.89);
\fill[sea!45] (16,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (17.45,13.25){$HO$};
\fill[sea!45] (17,12) rectangle ++(.90,.89);
\fill[sea!45] (17,11) rectangle ++(.90,.89);
\fill[sea!45] (17,10) rectangle ++(.90,.89);
\fill[sea!45] (17,9) rectangle ++(.90,.89);
\fill[sea!45] (17,8) rectangle ++(.90,.89);
\fill[sea!45] (17,7) rectangle ++(.90,.89);
\fill[sea!45] (17,6) rectangle ++(.90,.89);
\fill[sea!45] (17,5) rectangle ++(.90,.89);
\fill[sea!45] (17,4) rectangle ++(.90,.89);
\fill[sea!45] (17,3) rectangle ++(.90,.89);
\fill[sea!45] (17,2) rectangle ++(.90,.89);
\fill[sea!45] (17,1) rectangle ++(.90,.89);
\fill[sea!45] (17,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (18.45,13.25){$Hh$};
\fill[sea!45] (18,12) rectangle ++(.90,.89);
\fill[sea!45] (18,11) rectangle ++(.90,.89);
\fill[sea!45] (18,10) rectangle ++(.90,.89);
\fill[sea!45] (18,9) rectangle ++(.90,.89);
\fill[sea!45] (18,8) rectangle ++(.90,.89);
\fill[sea!45] (18,7) rectangle ++(.90,.89);
\fill[sea!45] (18,6) rectangle ++(.90,.89);
\fill[sea!45] (18,5) rectangle ++(.90,.89);
\fill[sea!45] (18,4) rectangle ++(.90,.89);
\fill[sea!45] (18,3) rectangle ++(.90,.89);
\fill[sea!45] (18,2) rectangle ++(.90,.89);
\fill[sea!45] (18,1) rectangle ++(.90,.89);
\fill[sea!45] (18,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (19.45,13.25){$Hl$};
\fill[sea!45] (19,12) rectangle ++(.90,.89);
\fill[ink] (19,11) rectangle ++(.90,.89);
\fill[ink] (19,10) rectangle ++(.90,.89);
\fill[ink] (19,9) rectangle ++(.90,.89);
\fill[ink] (19,8) rectangle ++(.90,.89);
\fill[ink] (19,7) rectangle ++(.90,.89);
\fill[ink] (19,6) rectangle ++(.90,.89);
\fill[ink] (19,5) rectangle ++(.90,.89);
\fill[ink] (19,4) rectangle ++(.90,.89);
\fill[ink] (19,3) rectangle ++(.90,.89);
\fill[ink] (19,2) rectangle ++(.90,.89);
\fill[ink] (19,1) rectangle ++(.90,.89);
\fill[ink] (19,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (20.45,13.25){$HH$};
\fill[sea!45] (20,12) rectangle ++(.90,.89);
\fill[sea!45] (20,11) rectangle ++(.90,.89);
\fill[sea!45] (20,10) rectangle ++(.90,.89);
\fill[sea!45] (20,9) rectangle ++(.90,.89);
\fill[sea!45] (20,8) rectangle ++(.90,.89);
\fill[sea!45] (20,7) rectangle ++(.90,.89);
\fill[sea!45] (20,6) rectangle ++(.90,.89);
\fill[sea!45] (20,5) rectangle ++(.90,.89);
\fill[sea!45] (20,4) rectangle ++(.90,.89);
\fill[sea!45] (20,3) rectangle ++(.90,.89);
\fill[sea!45] (20,2) rectangle ++(.90,.89);
\fill[sea!45] (20,1) rectangle ++(.90,.89);
\fill[sea!45] (20,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (21.45,13.25){$HM$};
\fill[sea!45] (21,12) rectangle ++(.90,.89);
\fill[ink] (21,11) rectangle ++(.90,.89);
\fill[gold] (21,10) rectangle ++(.90,.89);
\fill[ink] (21,9) rectangle ++(.90,.89);
\fill[ink] (21,8) rectangle ++(.90,.89);
\fill[ink] (21,7) rectangle ++(.90,.89);
\fill[ink] (21,6) rectangle ++(.90,.89);
\fill[ink] (21,5) rectangle ++(.90,.89);
\fill[ink] (21,4) rectangle ++(.90,.89);
\fill[ink] (21,3) rectangle ++(.90,.89);
\fill[ink] (21,2) rectangle ++(.90,.89);
\fill[ink] (21,1) rectangle ++(.90,.89);
\fill[ink] (21,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (22.45,13.25){$HL$};
\fill[sea!45] (22,12) rectangle ++(.90,.89);
\fill[ink] (22,11) rectangle ++(.90,.89);
\fill[ink] (22,10) rectangle ++(.90,.89);
\fill[ink] (22,9) rectangle ++(.90,.89);
\fill[ink] (22,8) rectangle ++(.90,.89);
\fill[ink] (22,7) rectangle ++(.90,.89);
\fill[ink] (22,6) rectangle ++(.90,.89);
\fill[ink] (22,5) rectangle ++(.90,.89);
\fill[ink] (22,4) rectangle ++(.90,.89);
\fill[ink] (22,3) rectangle ++(.90,.89);
\fill[ink] (22,2) rectangle ++(.90,.89);
\fill[ink] (22,1) rectangle ++(.90,.89);
\fill[ink] (22,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (23.45,13.25){$MO$};
\fill[ink] (23,12) rectangle ++(.90,.89);
\fill[ink] (23,11) rectangle ++(.90,.89);
\fill[ink] (23,10) rectangle ++(.90,.89);
\fill[ink] (23,9) rectangle ++(.90,.89);
\fill[ink] (23,8) rectangle ++(.90,.89);
\fill[ink] (23,7) rectangle ++(.90,.89);
\fill[ink] (23,6) rectangle ++(.90,.89);
\fill[ink] (23,5) rectangle ++(.90,.89);
\fill[ink] (23,4) rectangle ++(.90,.89);
\fill[ink] (23,3) rectangle ++(.90,.89);
\fill[ink] (23,2) rectangle ++(.90,.89);
\fill[ink] (23,1) rectangle ++(.90,.89);
\fill[ink] (23,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (24.45,13.25){$Mh$};
\fill[ink] (24,12) rectangle ++(.90,.89);
\fill[ink] (24,11) rectangle ++(.90,.89);
\fill[ink] (24,10) rectangle ++(.90,.89);
\fill[ink] (24,9) rectangle ++(.90,.89);
\fill[ink] (24,8) rectangle ++(.90,.89);
\fill[ink] (24,7) rectangle ++(.90,.89);
\fill[ink] (24,6) rectangle ++(.90,.89);
\fill[ink] (24,5) rectangle ++(.90,.89);
\fill[ink] (24,4) rectangle ++(.90,.89);
\fill[ink] (24,3) rectangle ++(.90,.89);
\fill[ink] (24,2) rectangle ++(.90,.89);
\fill[ink] (24,1) rectangle ++(.90,.89);
\fill[ink] (24,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (25.45,13.25){$Ml$};
\fill[ink] (25,12) rectangle ++(.90,.89);
\fill[gold] (25,11) rectangle ++(.90,.89);
\fill[gold] (25,10) rectangle ++(.90,.89);
\fill[gold] (25,9) rectangle ++(.90,.89);
\fill[ink] (25,8) rectangle ++(.90,.89);
\fill[ink] (25,7) rectangle ++(.90,.89);
\fill[ink] (25,6) rectangle ++(.90,.89);
\fill[ink] (25,5) rectangle ++(.90,.89);
\fill[ink] (25,4) rectangle ++(.90,.89);
\fill[ink] (25,3) rectangle ++(.90,.89);
\fill[ink] (25,2) rectangle ++(.90,.89);
\fill[ink] (25,1) rectangle ++(.90,.89);
\fill[ink] (25,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (26.45,13.25){$MH$};
\fill[ink] (26,12) rectangle ++(.90,.89);
\fill[ink] (26,11) rectangle ++(.90,.89);
\fill[ink] (26,10) rectangle ++(.90,.89);
\fill[ink] (26,9) rectangle ++(.90,.89);
\fill[ink] (26,8) rectangle ++(.90,.89);
\fill[ink] (26,7) rectangle ++(.90,.89);
\fill[ink] (26,6) rectangle ++(.90,.89);
\fill[ink] (26,5) rectangle ++(.90,.89);
\fill[ink] (26,4) rectangle ++(.90,.89);
\fill[ink] (26,3) rectangle ++(.90,.89);
\fill[ink] (26,2) rectangle ++(.90,.89);
\fill[ink] (26,1) rectangle ++(.90,.89);
\fill[ink] (26,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (27.45,13.25){$MM$};
\fill[ink] (27,12) rectangle ++(.90,.89);
\fill[ink] (27,11) rectangle ++(.90,.89);
\fill[ink] (27,10) rectangle ++(.90,.89);
\fill[ink] (27,9) rectangle ++(.90,.89);
\fill[ink] (27,8) rectangle ++(.90,.89);
\fill[ink] (27,7) rectangle ++(.90,.89);
\fill[ink] (27,6) rectangle ++(.90,.89);
\fill[ink] (27,5) rectangle ++(.90,.89);
\fill[ink] (27,4) rectangle ++(.90,.89);
\fill[ink] (27,3) rectangle ++(.90,.89);
\fill[ink] (27,2) rectangle ++(.90,.89);
\fill[ink] (27,1) rectangle ++(.90,.89);
\fill[ink] (27,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (28.45,13.25){$ML$};
\fill[ink] (28,12) rectangle ++(.90,.89);
\fill[gold] (28,11) rectangle ++(.90,.89);
\fill[gold] (28,10) rectangle ++(.90,.89);
\fill[gold] (28,9) rectangle ++(.90,.89);
\fill[gold] (28,8) rectangle ++(.90,.89);
\fill[gold] (28,7) rectangle ++(.90,.89);
\fill[ink] (28,6) rectangle ++(.90,.89);
\fill[gold] (28,5) rectangle ++(.90,.89);
\fill[gold] (28,4) rectangle ++(.90,.89);
\fill[ink] (28,3) rectangle ++(.90,.89);
\fill[gold] (28,2) rectangle ++(.90,.89);
\fill[ink] (28,1) rectangle ++(.90,.89);
\fill[ink] (28,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (29.45,13.25){$LO$};
\fill[sea!45] (29,12) rectangle ++(.90,.89);
\fill[sea!45] (29,11) rectangle ++(.90,.89);
\fill[sea!45] (29,10) rectangle ++(.90,.89);
\fill[sea!45] (29,9) rectangle ++(.90,.89);
\fill[sea!45] (29,8) rectangle ++(.90,.89);
\fill[sea!45] (29,7) rectangle ++(.90,.89);
\fill[sea!45] (29,6) rectangle ++(.90,.89);
\fill[sea!45] (29,5) rectangle ++(.90,.89);
\fill[sea!45] (29,4) rectangle ++(.90,.89);
\fill[sea!45] (29,3) rectangle ++(.90,.89);
\fill[sea!45] (29,2) rectangle ++(.90,.89);
\fill[sea!45] (29,1) rectangle ++(.90,.89);
\fill[sea!45] (29,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (30.45,13.25){$Lh$};
\fill[sea!45] (30,12) rectangle ++(.90,.89);
\fill[ink] (30,11) rectangle ++(.90,.89);
\fill[ink] (30,10) rectangle ++(.90,.89);
\fill[ink] (30,9) rectangle ++(.90,.89);
\fill[ink] (30,8) rectangle ++(.90,.89);
\fill[ink] (30,7) rectangle ++(.90,.89);
\fill[ink] (30,6) rectangle ++(.90,.89);
\fill[ink] (30,5) rectangle ++(.90,.89);
\fill[ink] (30,4) rectangle ++(.90,.89);
\fill[ink] (30,3) rectangle ++(.90,.89);
\fill[ink] (30,2) rectangle ++(.90,.89);
\fill[ink] (30,1) rectangle ++(.90,.89);
\fill[ink] (30,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (31.45,13.25){$Ll$};
\fill[sea!45] (31,12) rectangle ++(.90,.89);
\fill[sea!45] (31,11) rectangle ++(.90,.89);
\fill[sea!45] (31,10) rectangle ++(.90,.89);
\fill[sea!45] (31,9) rectangle ++(.90,.89);
\fill[sea!45] (31,8) rectangle ++(.90,.89);
\fill[sea!45] (31,7) rectangle ++(.90,.89);
\fill[sea!45] (31,6) rectangle ++(.90,.89);
\fill[sea!45] (31,5) rectangle ++(.90,.89);
\fill[sea!45] (31,4) rectangle ++(.90,.89);
\fill[sea!45] (31,3) rectangle ++(.90,.89);
\fill[sea!45] (31,2) rectangle ++(.90,.89);
\fill[sea!45] (31,1) rectangle ++(.90,.89);
\fill[sea!45] (31,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (32.45,13.25){$LH$};
\fill[sea!45] (32,12) rectangle ++(.90,.89);
\fill[ink] (32,11) rectangle ++(.90,.89);
\fill[ink] (32,10) rectangle ++(.90,.89);
\fill[ink] (32,9) rectangle ++(.90,.89);
\fill[ink] (32,8) rectangle ++(.90,.89);
\fill[ink] (32,7) rectangle ++(.90,.89);
\fill[ink] (32,6) rectangle ++(.90,.89);
\fill[ink] (32,5) rectangle ++(.90,.89);
\fill[ink] (32,4) rectangle ++(.90,.89);
\fill[ink] (32,3) rectangle ++(.90,.89);
\fill[ink] (32,2) rectangle ++(.90,.89);
\fill[ink] (32,1) rectangle ++(.90,.89);
\fill[ink] (32,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (33.45,13.25){$LM$};
\fill[sea!45] (33,12) rectangle ++(.90,.89);
\fill[ink] (33,11) rectangle ++(.90,.89);
\fill[ink] (33,10) rectangle ++(.90,.89);
\fill[ink] (33,9) rectangle ++(.90,.89);
\fill[ink] (33,8) rectangle ++(.90,.89);
\fill[ink] (33,7) rectangle ++(.90,.89);
\fill[ink] (33,6) rectangle ++(.90,.89);
\fill[ink] (33,5) rectangle ++(.90,.89);
\fill[ink] (33,4) rectangle ++(.90,.89);
\fill[ink] (33,3) rectangle ++(.90,.89);
\fill[ink] (33,2) rectangle ++(.90,.89);
\fill[ink] (33,1) rectangle ++(.90,.89);
\fill[ink] (33,0) rectangle ++(.90,.89);
\node[rotate=65,anchor=west] at (34.45,13.25){$LL$};
\fill[sea!45] (34,12) rectangle ++(.90,.89);
\fill[sea!45] (34,11) rectangle ++(.90,.89);
\fill[sea!45] (34,10) rectangle ++(.90,.89);
\fill[sea!45] (34,9) rectangle ++(.90,.89);
\fill[sea!45] (34,8) rectangle ++(.90,.89);
\fill[sea!45] (34,7) rectangle ++(.90,.89);
\fill[sea!45] (34,6) rectangle ++(.90,.89);
\fill[sea!45] (34,5) rectangle ++(.90,.89);
\fill[sea!45] (34,4) rectangle ++(.90,.89);
\fill[sea!45] (34,3) rectangle ++(.90,.89);
\fill[sea!45] (34,2) rectangle ++(.90,.89);
\fill[sea!45] (34,1) rectangle ++(.90,.89);
\fill[sea!45] (34,0) rectangle ++(.90,.89);
\node[anchor=east] at (0,12.5) {$e_A$};
\node[anchor=east] at (0,11.5) {$p_0$};
\node[anchor=east] at (0,10.5) {$p_1$};
\node[anchor=east] at (0,9.5) {$p_2$};
\node[anchor=east] at (0,8.5) {$Fp_0$};
\node[anchor=east] at (0,7.5) {$Fp_1$};
\node[anchor=east] at (0,6.5) {$Gp_1$};
\node[anchor=east] at (0,5.5) {$Fp_2$};
\node[anchor=east] at (0,4.5) {$F^2p_0$};
\node[anchor=east] at (0,3.5) {$F^2p_1$};
\node[anchor=east] at (0,2.5) {$F^2p_2$};
\node[anchor=east] at (0,1.5) {$F^3p_0$};
\node[anchor=east] at (0,0.5) {$F^3p_2$};
\fill[ink!15] (0,-1.9) rectangle ++(.85,.85);
\node[anchor=west] at (1,-1.48) {Zero};
\fill[gold] (6.7,-1.9) rectangle ++(.85,.85);
\node[anchor=west] at (7.7,-1.48) {Identity};
\fill[sea!45] (15.5,-1.9) rectangle ++(.85,.85);
\node[anchor=west] at (16.5,-1.48) {One atom};
\fill[ink] (26.1,-1.9) rectangle ++(.85,.85);
\node[anchor=west] at (27.1,-1.48) {Two atoms};
\end{tikzpicture}
\caption{How the 26 inequalities close. Each cell records the proof for one atom and one ordered pair of output rows. Swapping the two output rows gives the checks for the other 13 atoms. The omitted pair $OO$ always gives zero. An identity closes exactly, while a two-atom comparison can shift the two tangent intercepts.}\label{fig:cases}
\end{figure}
\subsection{A smaller uniform remainder}

Let $\kappa=\max_{v_i>0}(1+u_i/v_i)$ over the certificate. For one atom set $a=v\hat J$, $b=v\epsilon$, $z=a+b$. Its new second coordinate is at most $B_K(a)+\kappa b$. We have $0\le a\le1$ and $a\le z\le2$. Choose $K=\kappa+2c\ln2$. Since $2\ln2\ge1$, we have $K-c\ge\kappa$.

If $0<z\le1$, the tangent to $B_K$ at $z$ has slope at least $\kappa$. Evaluating that tangent at $a$ gives $B_K(a)+\kappa b\le B_K(z)$. The case $z=0$ is immediate.

If $1\le z\le2$, use the tangent at one. As $a\le1$,
\[
B_K(a)+\kappa b\le K+(K-c)(a-1)+\kappa b\le K+\kappa(z-1).
\]
Convexity of $z\ln z$ gives $z\ln z\le 2\ln2\,(z-1)$ on this interval, proving $K+\kappa(z-1)\le B_K(z)$. The restriction $a\le1$ is essential to this argument. It saves $c(1-\ln 2)$ over the estimate $\kappa+c(1+\ln2)$ obtained by allowing $a$ to range up to two. We make no optimality claim for the additive term.

The zero-slack constant one cannot hold in general. Seed at $(1,0,0)$ and give A a single action with loss one and row $(1/2,0,1/2)$. Both other states go to C at zero loss. Both evaluations at A equal $3/2$, yet $1+c\ln(2/3)<1$. This failure occurs even when the two evaluations agree.

\subsection{From one block to the horizon}

At each reset a common row adds separate constant offsets to the shared and split vectors. Both recursions propagate those constants unchanged. The total evaluations therefore sum the block outputs, each averaged under the next reset row, or under the last readout or selected point mass. Apply the tangent bound at $1/m$ to every coordinate before averaging and summing. The intercepts sum to $c$, so
\[
 S_T\le (K+c\ln m-c)J_T+c\le(K+c\ln m)J_T.
\]
The last inequality uses the floor. Replacing $m$ by $T$ now loses information. A long block can produce a large ratio but leaves fewer dates for the repetitions needed to reach the floor.

\topic{Charging the length of a block.} Remove inherited constants and let $j,s$ denote an isolated block's output after $d$ dates, including its seed. At every coordinate $s\le d j$. This holds at the seed. If it holds at depth $d$, the next split update is bounded by
\[
 \max l+d\max Pj\le (1+d)\max(l+Pj),
\]
using nonnegativity twice. Averaging under the readout preserves this inequality. It follows that only blocks of length $d>R$ can contribute positively to $S_T-RJ_T$ for any $R>0$. There are at most $T/R$ such blocks. Set $t=\exp((K-R)/c-1)$ in the tangent inequality. Its slope is $R$, so each long block contributes at most $ct$. Thus even without a floor,
\begin{equation}
 S_T-RJ_T\le \frac{cT}{R}\exp\!\left(\frac{K-R}{c}-1\right).
 \label{eq:paid}
\end{equation}
For $T>1$ put $u=\ln T$ and $R=K+c(u-\ln u)$. Then $t=u/(eT)$ and $R\ge cu/2$, since $\ln(u/2)\le u/2-1$ and $\ln2\le1$. The right side of \eqref{eq:paid} is at most $2/e$. Dividing by $J_T\ge1$ proves the announced upper estimate, with room to spare.

For the reverse inequality, count the readout and each padding date in Theorem~\ref{th:cycle} as a zero-loss seed with no following active dates. This puts the witness in the same class. For the largest $k$ with $H_k\le T$, the bounds $H_k\le T<H_{k+1}$ give
\[
 \ln T=k\ln(1/\sigma)+\ln k+O(1),\qquad \ln k=\ln\ln T+O(1).
\]
The achieved ratio is at least $1+k\Gamma$, which proves the matching lower estimate.\done

\begin{corollary}
Let $A^{\rm blk}_3$ be \eqref{eq:A} restricted to these blocks, with no exposure floor. Then $A^{\rm blk}_3(R)=\Theta(e^{-R/c}/R)$ as $R\to\infty$.
\end{corollary}
\proof Equation~\eqref{eq:paid} gives the upper bound. Use just one cycle block with $k=\lceil R/\Gamma\rceil$ cycles and its common readout. Its ratio exceeds $R$ by at least one and its shared output is $2\sigma^k/(\rho-1)$. Divide by $3k+2$ and use $\sigma^k\ge\sigma e^{-R/c}$.\done

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=0.385cm,y=.62cm,font=\small]
\draw[ink!14] (0,0) -- (25,0);
\node[anchor=east] at (0,0) {0.64};
\draw[ink!14] (0,2) -- (25,2);
\node[anchor=east] at (0,2) {0.68};
\draw[ink!14] (0,4) -- (25,4);
\node[anchor=east] at (0,4) {0.72};
\draw[ink!14] (0,6) -- (25,6);
\node[anchor=east] at (0,6) {0.76};
\draw[ink!14] (0,8) -- (25,8);
\node[anchor=east] at (0,8) {0.80};
\draw[ink!14] (0,10) -- (25,10);
\node[anchor=east] at (0,10) {0.84};
\node[anchor=north] at (0,0) {0};
\node[anchor=north] at (5,0) {5};
\node[anchor=north] at (10,0) {10};
\node[anchor=north] at (15,0) {15};
\node[anchor=north] at (20,0) {20};
\node[anchor=north] at (25,0) {25};
\draw[ink!60] (0,10)--(0,0)--(25,0); \node at (12.5,-1.05) {\normalsize$\log_{10} T$};
\node[rotate=90] at (-3.1,5) {Ratio bound divided by $\ln T$};
\draw[ink,dashed] (0,4.067376022224084) -- (25,4.067376022224084);
\node[anchor=west,ink] at (25,4.067376022224084) {Two states};
\fill[ink] (1.6812412373755872,6.747665021099314) circle (.047cm);
\fill[ink] (2.4082399653118496,4.067376022224084) circle (.047cm);
\fill[ink] (3.1072099696478683,2.942479438593365) circle (.047cm);
\fill[ink] (3.7884512070234555,2.390925856305709) circle (.047cm);
\fill[ink] (4.457457987982031,2.100841572923623) circle (.047cm);
\fill[ink] (5.11750992628768,1.9457656679756075) circle (.047cm);
\fill[ink] (5.770722440063024,1.8662132664153785) circle (.047cm);
\fill[ink] (6.418539921951662,1.8312519034077712) circle (.047cm);
\fill[ink] (7.061992598437849,1.8235932305601776) circle (.047cm);
\fill[ink] (7.701841150655211,1.833038626067135) circle (.047cm);
\fill[ink] (8.338663248242385,1.8533173523483826) circle (.047cm);
\fill[ink] (8.972907922941749,1.8804476701471062) circle (.047cm);
\fill[ink] (9.604931137647155,1.911837238557046) circle (.047cm);
\fill[ink] (10.23501985257536,1.9457656679756075) circle (.047cm);
\fill[ink] (10.863408782625672,1.9810750938657862) circle (.047cm);
\fill[ink] (11.490292357678667,2.01697898937459) circle (.047cm);
\fill[ink] (12.115833444856152,2.0529406982936313) circle (.047cm);
\fill[ink] (12.740169830895267,2.088594396133997) circle (.047cm);
\fill[ink] (13.363419121293168,2.123692586413978) circle (.047cm);
\fill[ink] (13.985682498709416,2.1580705938134157) circle (.047cm);
\fill[ink] (14.607047645232765,2.1916221757337206) circle (.047cm);
\fill[ink] (15.22759104225474,2.2242825432968405) circle (.047cm);
\fill[ink] (15.847379800543134,2.2560164021852405) circle (.047cm);
\fill[ink] (16.466473131169877,2.2868094446716505) circle (.047cm);
\fill[ink] (17.08492353868601,2.3166622456234744) circle (.047cm);
\fill[ink] (17.702777797197204,2.3455858526799265) circle (.047cm);
\fill[ink] (18.320077755081904,2.3735985828461814) circle (.047cm);
\fill[ink] (18.93686100323057,2.4007236861348757) circle (.047cm);
\fill[ink] (19.553161433673143,2.426987637445438) circle (.047cm);
\fill[ink] (20.16900970948674,2.4524188869006203) circle (.047cm);
\fill[ink] (20.784433662372685,2.47704694680444) circle (.047cm);
\fill[ink] (21.399458630865013,2.500901727049171) circle (.047cm);
\fill[ink] (22.014107749500997,2.524013054670288) circle (.047cm);
\fill[ink] (22.628402197245972,2.546410330332338) circle (.047cm);
\fill[ink] (23.24236141187364,2.568122286858787) circle (.047cm);
\fill[ink] (23.85600327575142,2.5891768238863797) circle (.047cm);
\fill[ink] (24.46934427748907,2.609600899294856) circle (.047cm);
\draw[gold,dashed] (0,7.8253316651678615) -- (25,7.8253316651678615);
\node[anchor=west,gold] at (25,7.705331665167861) {Relay};
\fill[gold] (1.160272505103306,8.30389656380591) rectangle ++(.19,.12);
\fill[gold] (2.0663680022349746,4.778083534716892) rectangle ++(.19,.12);
\fill[gold] (2.9319416279590294,3.8090829955054963) rectangle ++(.19,.12);
\fill[gold] (3.7677275283179745,3.5434912967096377) rectangle ++(.19,.12);
\fill[gold] (4.581474121169098,3.53937403323583) rectangle ++(.19,.12);
\fill[gold] (5.38095433153683,3.6292159839497895) rectangle ++(.19,.12);
\fill[gold] (6.170084454603621,3.755236640872471) rectangle ++(.19,.12);
\fill[gold] (6.951438854580373,3.8926922755059645) rectangle ++(.19,.12);
\fill[gold] (7.72674226209119,4.030605363624106) rectangle ++(.19,.12);
\fill[gold] (8.497206574964727,4.164033486835499) rectangle ++(.19,.12);
\fill[gold] (9.263713847100123,4.29086505641587) rectangle ++(.19,.12);
\fill[gold] (10.026924744410938,4.4103669449428775) rectangle ++(.19,.12);
\fill[gold] (10.787347227372914,4.522482322987414) rectangle ++(.19,.12);
\fill[gold] (11.545380189010709,4.627482161567802) rectangle ++(.19,.12);
\fill[gold] (12.301342612878685,4.725785956307937) rectangle ++(.19,.12);
\fill[gold] (13.0554935868589,4.817868367104249) rectangle ++(.19,.12);
\fill[gold] (13.808046419266791,4.904210678795278) rectangle ++(.19,.12);
\fill[gold] (14.559178826919737,4.9852762171712905) rectangle ++(.19,.12);
\fill[gold] (15.309040437815488,5.0614987488291625) rectangle ++(.19,.12);
\fill[gold] (16.057758415444983,5.133277943477987) rectangle ++(.19,.12);
\fill[gold] (16.805441742241097,5.200978639734049) rectangle ++(.19,.12);
\fill[gold] (17.552184528373118,5.264932096726665) rectangle ++(.19,.12);
\fill[gold] (18.29806860046975,5.325438211358973) rectangle ++(.19,.12);
\fill[gold] (19.04316555049881,5.382768129973081) rectangle ++(.19,.12);
\fill[gold] (19.787538374504496,5.437166939035891) rectangle ++(.19,.12);
\fill[gold] (20.531242795943612,5.488856266402131) rectangle ++(.19,.12);
\fill[gold] (21.274328343773327,5.5380367092411005) rectangle ++(.19,.12);
\fill[gold] (22.016839237887837,5.58489005306032) rectangle ++(.19,.12);
\fill[gold] (22.758815121793752,5.629581273458888) rectangle ++(.19,.12);
\fill[gold] (23.500291673098637,5.672260327034461) rectangle ++(.19,.12);
\fill[gold] (24.241301115477714,5.713063745387436) rectangle ++(.19,.12);
\draw[sea,dashed] (0,9.44611397626917) -- (25,9.44611397626917);
\node[anchor=west,sea] at (25,9.606113976269171) {Three-date cycle};
\fill[sea] (2.041392685158225,2.025959109960529) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (3.3916407034923877,2.536927624046753) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (4.676172143304177,3.2439513058012515) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (5.927955188610666,3.8426195086290083) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (7.159342288364252,4.335469263877606) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (8.37699028894005,4.7436628813772135) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (9.58475537943148,5.086347042109418) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (10.785068157543595,5.378074053250653) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (11.979560074027411,5.629596023304256) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (13.169379321021365,5.848896031152217) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (14.355364653626005,6.041983683107032) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (15.53814747246685,6.213455492117103) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (16.71821499914412,6.366882727818551) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (17.895951085484917,6.5050811368749235) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (19.071663533508794,6.630300874770417) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (20.24560294648344,6.7443622778477925) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (21.417976078322557,6.848754430920788) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (22.588955502302316,6.944707806242383) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (23.758686753512603,7.033248558751891) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\fill[sea] (24.92729369794306,7.115239650872024) -- ++(.16,-.17) -- ++(-.32,0) -- cycle;
\end{tikzpicture}
\caption{Slow convergence at the unit floor. Points show guaranteed ratios divided by $\ln T$ for integer $k\ge1$ in the displayed window. The first two-state point lies above the window. Circles use $(k+1)4^k$ dates, squares use the two-step relay on $(2k+1)\lceil(16/3)^k\rceil$ dates and triangles use the guarantee $1+k\Gamma$ at $H_k$. Dashed lines show the three limiting coefficients. The points give lower bounds on the finite optima.}\label{fig:rates}
\end{figure}
\subsection{Filling the gaps between replication horizons}\label{sec:mix}
The integer number of cycles can make a visible difference even for long horizons. Extending every copy by one cycle multiplies the required time by approximately $1/\sigma$, about fourteen. We can instead allocate part of the required exposure to each of two successive lengths.

\begin{proposition}\label{pr:interpolation}
Let $b=\ln(1/\sigma)$ and $\theta_*=1/b-\sigma/(1-\sigma)$. At the unit floor,
\begin{align*}
\liminf_{T\to\infty}\left[D^{\rm blk}_3(T)-c(\ln T-\ln\ln T)\right]
 &\ge 1+\frac{7-\rho}{17}-c\ln\frac{3(\rho-1)}{2b}\\
 &\quad+\theta_*\Gamma-c\ln(1+\theta_*(1/\sigma-1))\\
 &\approx 0.03212 .
\end{align*}
\end{proposition}
\proof For the weighted readout of Section~5, let $j_k$ be the shared increment and $r_k$ the ratio after $k$ cycles. With $\tau=(5-\rho)/128$,
\[
 j_k=\frac{2\sigma^k}{\rho-1},\qquad
 r_k=1+k\Gamma+\frac{7-\rho}{17}\left(1-(\tau/\sigma)^k\right).
\]
Indeed $y_k=(\sigma^k-\tau^k)/\rho$ by the characteristic equation of $P_*$ and the values $y_0=0$, $y_1=1/64$. Substitution in the adjusted coordinate $a$ of Section~5 gives the formula for $r_k$.

Write $d_k=3k+2$, $F_k=d_k/j_k$ and $G_k=F_k+d_k+d_{k+1}$. For $G_k\le T<G_{k+1}$ choose $\theta\in[0,1)$ with $T=(1-\theta)G_k+\theta G_{k+1}$. Use
\[
 \left\lceil(1-\theta)/j_k\right\rceil\quad\text{and}\quad
 \left\lceil\theta/j_{k+1}\right\rceil
\]
copies of the respective lengths, padding if necessary. Their unrounded cost is $(1-\theta)F_k+\theta F_{k+1}$. Rounding adds at most $d_k+d_{k+1}$ dates, which the definition of $G_k$ reserves. Shared exposure reaches one. The fraction of exposure supplied by the longer blocks is $\theta+O(j_k)$ uniformly in $\theta$. Since $r_{k+1}-r_k$ stays bounded, the achieved ratio is $1+(7-\rho)/17+k\Gamma+\theta\Gamma+o(1)$.

Uniformly in $\theta$, we have $T/F_k=1+\theta(1/\sigma-1)+o(1)$ and $\ln\ln T=\ln k+\ln b+o(1)$. Subtracting the two leading terms gives the displayed expression with $\theta$ in place of $\theta_*$. The function of $\theta$ is strictly convex and has equal values at zero and one. Its derivative vanishes at $\theta_*$, proving the bound.\done

\section{The unrestricted three-state coefficient}\label{sec:unrestricted}
The reference state served two purposes in Section~6. It gave each date a common value to subtract and left at most half the transition mass on the other two states. Neither property is automatic. For example, the rows
\[
 (1/2,1/2,0),\qquad(0,1/2,1/2),\qquad(1/2,0,1/2)
\]
have diameter $1/2$ and no common positive coordinate. They can occur as singleton menus on the same date. The replacement for a common state is a common lower bound on the value carried by every row. We obtain it by ordering the shared values anew at each date.

\begin{theorem}\label{th:free}
Let $|E|\le3$, with losses in $[0,1]$ and variation bounds $\alpha\le1/4$, $\beta\le1/2$. For every $T\ge1$ and state $i$ with $J_T(i)>0$,
\begin{equation}
 \frac{S_T(i)}{J_T(i)}\le c\ln\frac{T}{J_T(i)}+K_0,\qquad K_0=\frac{40241}{10000}.
 \label{eq:free}
\end{equation}
At $(\alpha,\beta)=(1/4,1/2)$ with unit floor, without a reset or absorption requirement,
\[
 \lim_{T\to\infty}\frac{D_3(T)}{\ln T}
 =c=\frac{153-\sqrt{17}}{68\ln(80-16\sqrt{17})}.
\]
\end{theorem}

\subsection{Changing the baseline}
Write $\mathcal I(x,y,u,v)$ for all 26 inequalities of Section~6 with constant $K_0$, shared vector $(x,y)\ge0$ and split vector $(u,v)$. The split components may be negative. The vertex reduction, the two-weight tangent argument and the slack estimate all apply with this convention. Convexity uses the shared masses only, and split values enter linearly. Nonnegative atom weights also allow either split value to be decreased. Use $(p,q)$ for a normalized atom in this subsection, so the test is
\[
 p_1u+p_2v+q_1x+q_2y\le B_{K_0}(p_1x+p_2y).
\]

\begin{lemma}\label{lem:rebase}
If $\mathcal I(x,y,u,v)$ holds, $u\le Rx$, $v\le Ry$ and $0\le d\le\min(x,y)$, then
\[
 \mathcal I(x-d,y-d,u-Rd,v-Rd)
\]
holds for any real $R$ satisfying those inequalities.
\end{lemma}
\proof By symmetry take $y\le x$. Each test defines a convex set of shifts, since its left side is affine and the right side concave. It suffices to treat $d=y$. Here $v-Ry\le0$. Write $L$ for the slope of any tangent to $B_{K_0}$. For $L\le R$, the old coordinate bound on $u$ gives the same tangent bound on $u-Ry$ at $x-y$. For $L>R$, use $u-Ry\le R(x-y)$ and the nonnegative tangent intercept. Taking the infimum gives $u-Ry\le B_{K_0}(x-y)$, including at zero.

For the other atoms, the single-coordinate seed tests in Section~6 give $q_1\le-cp_1\ln p_1$. With $z=x-y$,
\[
 p_1 B_{K_0}(z)+q_1 z\le B_{K_0}(p_1z).
\]
The zero cases follow by continuity. This proves all endpoint inequalities.\done

\subsection{Two cumulative probabilities suffice}
\topic{Proof of Theorem~\ref{th:free}.} Fix a tangent parameter $t>0$ throughout the recursion and let
\[
 R=K_0-c(1+\ln t),\qquad w_n=nct,\qquad m=\min_i J_n(i).
\]
We maintain $0\le J_n(i)-m\le2$ and $S_n(i)\le w_n+RJ_n(i)$, together with $\mathcal I$ on every pair of states, using the centered coordinates
\[
 X_i=J_n(i)-m,\qquad U_i=S_n(i)-w_n-Rm .
\]
Initially all four inputs are zero. In particular, the induction always provides $U_i\le RX_i$. A state of minimum shared value may therefore be dropped from an upper estimate of the centered split continuation.

Order the states by $J_n$, from highest to lowest. Write $X\ge Y\ge0$ for the top two centered values, $U,V$ for their split counterparts. For a transition row $p$, let $A_p,B_p$ be its probabilities of those two states. With fewer than three states one can append copies of a minimum state with no incoming mass. Break ties arbitrarily. Over all rows of this date, set
\[
 h=\inf_p A_p,\qquad l=\inf_p(A_p+B_p),\qquad
 \mu=h(X-Y)+lY .
\]
Total variation controls each event, so $A_p-h$ and $A_p+B_p-l$ lie in $[0,1/2]$. Although different rows can give the two infima, $0\le h\le l$. Thus
\begin{equation}
 0\le A_pX+B_pY-\mu=(A_p-h)(X-Y)+(A_p+B_p-l)Y\le X/2\le1.
 \label{eq:tails}
\end{equation}
The right side limits the amount carried to the next date. The lower bound gives the provisional baseline $d=m+\mu$.

Fix an output state. Choose $p$ maximizing split continuation and $q$ maximizing loss in its menu. Abbreviate $A=A_p,B=B_p$. We need a residual row $(a,b)$ with
\[
 0\le a\le A,\quad 0\le b\le B,\quad a+b\le1/2,\qquad
 aX+bY=AX+BY-\mu .
\]
If $B\ge l-h$, take $(a,b)=(A-h,B-l+h)$. Otherwise set $b=0$ and $a=(AX+BY-\mu)/X$ when $X>0$, taking $a=0$ at zero. Equation~\eqref{eq:tails} gives $0\le a\le1/2$ in the latter case, and $B<l-h$ gives $a\le A$. Removing these amounts of probability costs at most $R\mu$ in split value, since
\[
 AU+BV-R\mu\le aU+bV .
\]
This is where centering the split vector with the same slope matters. The estimate uses $U\le RX$ and $V\le RY$ even if $R$ is negative.

The loss advantage $\Delta=(p-q)J_n$ must also fit the residual row. We claim
\[
 \Delta\le\min(a,1/4)(X-Y)+\min(a+b,1/4)Y .
\]
First, $\Delta\le aX+bY$ by the lower bound in \eqref{eq:tails} for $q$. Second, within-menu variation bounds both cumulative probability differences by $1/4$, giving $\Delta\le X/4$. These estimates cover $a+b\le1/4$ and $a\ge1/4$, respectively. In the remaining case $a<1/4<a+b$, we have $b>0$, hence $a=A-h$. Now $A-A_q\le a$ and $A+B-A_q-B_q\le1/4$ give the claim.

\subsection{One tangent intercept per date}
Write $j'=J_{n+1}(i)-d$, $s'=S_{n+1}(i)-w_n-Rd$. Applying \eqref{eq:tails} to a shared maximizer gives $j'\le2$. Applying it to $p$ and using nonnegative losses gives $\epsilon=j'-(aX+bY)\ge0$. The loss of $q$ is at most $J_{n+1}(i)-qJ_n$. The split update therefore satisfies
\[
 s'\le aU+bV+\Delta+\epsilon
 \le aU+bV+\delta((a,b), (X,Y))+\epsilon .
\]
These are precisely the row and slack inequalities of Section~6. No simultaneous choice of a physical row attaining the two infima has been made. The argument applies to every pair of output states with the same input coordinates and baseline. Consequently $\mathcal I$ holds on those pairs.

The coordinate tangent at $t$ gives $s'\le Rj'+ct$. In original units this is $S_{n+1}(i)\le w_{n+1}+RJ_{n+1}(i)$. Subtract $ct$ from each provisional split coordinate. All inequalities persist, and the new split coordinates are bounded by $Rj'$. The actual minimum exceeds $d$ by some $\xi\in[0,\min_i j'_i]$. Lemma~\ref{lem:rebase} allows the further shift $(\xi,R\xi)$ on each pair. This restores the induction hypotheses, including the upper bound of two on centered shared values.

We have proved for every $t>0$ that
\begin{equation}
 S_T(i)\le Tct+[K_0-c(1+\ln t)]J_T(i).
 \label{eq:global-tangent}
\end{equation}
If $J_T(i)=0$, let $t$ decrease to zero. Otherwise take $t=J_T(i)/T$ to obtain \eqref{eq:free}. At the unit floor this gives $D_3(T)\le c\ln T+K_0$. Theorem~\ref{th:cycle} gives the matching lower limit.\done

\topic{Two consequences.} Any fixed floor $j_0>0$ gives the same leading coefficient at the benchmark diameters. Replace the copy count in Theorem~\ref{th:cycle} by $\lceil j_0(\rho-1)/(2\sigma^k)\rceil$. This changes the logarithm of the required horizon by a bounded amount, while \eqref{eq:free} gives $c\ln(T/j_0)+K_0$. Without a floor, choosing $t=\exp((K_0-R)/c-1)$ in \eqref{eq:global-tangent} gives $A_3(R)\le ct$. The block construction gives a lower bound of order $e^{-R/c}/R$. In particular,
\[
 \lim_{R\to\infty} A_3(R)^{1/R}=e^{-1/c}.
\]
The remaining factor of $R$ is the cost of counting one intercept per date instead of one per sufficiently long block. An unrestricted sequence has no prescribed block boundaries.

\subsection{A terminal change of transition rows}\label{sec:harvest}
A date that moves C can collect part of the exposure left in the two active coordinates. Here is a concrete use of this freedom. Start with the unit seed at A, run $k$ cycles from Section~5, then use $m$ additional dates. At each additional date offer a zero-loss row from $P$ and a second row from $Q$ with the loss specified below,
\[
 4P=\begin{pmatrix}2&2&0\\1&3&0\\0&2&2\end{pmatrix},\qquad
 4Q=\begin{pmatrix}1&2&1\\0&3&1\\0&2&2\end{pmatrix},\qquad
 l=\tfrac14(J_A-J_C)(1,1,0)^\top.
\]
Every row puts at least half its mass on B and paired rows differ by at most $1/4$ in total variation. The shared alternatives tie. Indeed $J'=PJ$ and $J'_A-J'_C=(J_A-J_C)/2$. The initial difference lies in $[0,1]$, so the loss is feasible. The split recursion uses $P$ because $S_A-S_C$ starts nonnegative and its next value is half its current value plus $l_A$. Hence $S'=PS+l$. This step cannot be an active date of Section~6 since C now moves to B with probability $1/2$.

Write $x,y,u,v$ for the four cycle outputs as in Section~5. On the first two coordinates the stochastic matrix has stationary weights $(1/3,2/3)$ and contracts differences by $1/4$. Each additional date contributes the same immediate loss to both coordinates. Summing the geometric series therefore gives the exact readout at B,
\begin{align*}
 j_m&=(x+2y)/3-4^{-m}(x-y)/3,\\
 s_m&=(u+2v)/3-4^{-m}(u-v)/3+(1-2^{-m})x/2 .
\end{align*}
The final term explains the benefit of moving the reference state. Even an arbitrarily long continuation of this type adds at most $x/2$ in direct loss. For $m\ge1$ we have $j_m\ge x/4$, so this term contributes at most two to the ratio.

\topic{Matching the reset to the readout.} At each seed use the same deterministic transition to B at all three states. Both recursions preserve constant shifts. Thus $N=\lceil1/j_m\rceil$ copies give exactly $Nj_m,Ns_m$ at B in $T=N(1+3k+m)$ dates. A reset averaging A and B would accumulate the average on the first $N-1$ blocks and read B only on the last. Those are different evaluations.

For $k=1,m=2$ one has $(j_m,s_m)=(31,133)/1024$. With 34 copies, $J_{204}(B)=527/512$ and the ratio is $133/31>4.29$. For comparison, the unextended one-cycle output has coordinate ratios $13/4$ and $4$. Any averaging of these coordinates yields a ratio at most four. This compares specified schedules and gives no ordering of optimal values between the two three-state classes.

\begin{corollary}\label{cor:short}
At $T=1{,}546{,}907{,}599{,}446$ and unit floor,
\[
 D_2(T)<21.968<21.973<D_3(T).
\]
\end{corollary}
\proof Take $k=9,m=5$. Iteration of $P_*,Q_*$ and the preceding formulas gives
\[
 (j_5,s_5)=2^{-64}(393522247,8647254509),\qquad N=46875987862.
\]
The ratio exceeds $21.973$ by cross multiplication. For the upper bound take $R=85/4$ in \eqref{eq:external}. Since $\sqrt2>1.414$ and $\ln4>1.386$,
\[
 D_2(T)\le\frac{85}{4}+\frac{4T}{4^{21}\sqrt2\,\ln4}
 <\frac{85}{4}+\frac{4T}{4^{21}(1.414)(1.386)}<21.968.
\]
For the logarithm retain the first four terms of $4\sum_{h\ge0}3^{-2h-1}/(2h+1)$. This proves the comparison.\done

The shorter witness still has a large horizon. Its value is that it separates the two suprema without estimating an asymptotic remainder. It does not imply a larger leading coefficient. In fact for fixed $m\ge1$ the coefficient of these repeated blocks remains $c$. To see this, diagonalize $P_*$ with eigenvalues $\sigma$ and $\tau=(5-\rho)/128$. If $H$ is the spectral projection for $\sigma$, then $HQ_*H=\sigma\Gamma H$ by the adjoint equations in Section~6. In the sum $\sum_{i=0}^{k-1}P_*^iQ_*P_*^{k-1-i}$ the leading term is $k\Gamma\sigma^k H$. Terms mixing the projections are $O(\sigma^k)$ by geometric summation, as is the term in $k\tau^{k-1}$. Consequently $j_m$ is of order $\sigma^k$, $s_m/j_m=k\Gamma+O(1)$ and $\ln T=k\ln(1/\sigma)+O(\ln k)$.

\section{Limits, checks and scope}\label{sec:checks}
\subsection{A joint limit for small time steps}
One might compare an excess at multiplier one with the limit of its $R$th root and infer a failure of commutation of limits. A finite multiplier and an asymptotic rate are different objects. We give a direct check, since the constants in \eqref{eq:upper} are not uniform as $\beta$ approaches one.

\begin{corollary}
For fixed $\kappa>0$, put $\alpha=\kappa h$ and $\beta=1-h$. Along every sequence $R\to\infty$, $h\downarrow0$, one has $A_2(R)^{1/R}\to e^{-1/\kappa}$.
\end{corollary}

\proof We use two finite estimates from the separate two-state development. Write $\gamma=\alpha/(1-\beta+\alpha)$. For $0<\alpha<\beta<1$, $R\ge2$, $M\ge1$ an integer and $k=\lceil R\beta/\alpha\rceil$, those estimates are
\begin{equation}
 \frac{\min\{1,(1-\beta)/\alpha\}(1-\beta^M)\beta^k}
      {(1-\beta)(M+k)}
 \le A_2(R)\le
 \frac{\gamma(1-\eta)}{\eta^2\ln(1/\eta)}\,\eta^R .
 \label{eq:external}
\end{equation}
For the lower bound replace the unit terminal seed by $M$ dates with survival $\beta$ and live loss $\min\{1,(1-\beta)/\alpha\}$. Both values equal that loss times $(1-\beta^M)/(1-\beta)$. Each subsequent ramp loss is admissible since $\alpha$ times the seed is at most one. The upper estimate in \eqref{eq:external} is an explicit input from the formal development. The asymptotic separation and the sharp block theorem are independent of it.

For small $h$, $\eta=\beta^{\beta/\alpha}\to e^{-1/\kappa}$ and $\gamma=\kappa/(1+\kappa)$. With $M=\lceil1/h\rceil$ we have $\beta^M\le e^{-1}$, $\beta^k\ge\beta\eta^R$ and $h(M+k)\le1+2h+R/\kappa$. Thus $A_2(R)/\eta^R$ is bounded above by a constant and below by a positive constant times $1/R$, uniformly for small $h$. Taking roots proves the assertion.\done

This does not establish the existence of the inner small-step limit of $A_2(R)$ at each fixed $R$. Nor does it justify moving other limits through a supremum over state counts or cycle lengths.

\subsection{Numerical checks designed to detect an incorrect shift}
We checked \eqref{eq:delta} and a strengthened version of \eqref{eq:shift} with rational arithmetic. Dividing by $e^{\lambda s}$ permits the multiplier $p$ on the translated positive part in place of $e^{-\lambda a}$. The resulting inequality is piecewise affine. Its endpoints, the two breakpoints of the indicator and the old and new hinge locations suffice to check the full interval, since the interval endpoints bearing a penalty impose the stronger adjacent conditions.

Ten diameter pairs, four real cutoffs, 28 trajectories per pair and cutoff, and 26 updates per trajectory produced 29,120 updates. Trying both labels at ties gave 31,947 profile pairs. All 134,523 checks at the selected points passed, including cases with $q<\alpha$, $q>\beta$, zero profiles, and positive increments when the maximizing label changed. Replacing $a$ by $a/2$ while keeping the same test points caused failures on 5,460 profile pairs. The negative control shows that the checks can detect a translation error. It supplies no estimate of the probability that a proof is correct.

The same script checked 76 two-state constructions and 200 three-state constructions, with resets and padding. Table~\ref{tab:num} illustrates why a single choice of $d$ would be insufficient.
\begin{table}[!ht]
\caption{Coefficients multiplying $\ln T$. The final three columns are lower bounds for three states from Section~4 alone.}\label{tab:num}
\centering
\begin{tabular*}{.90\linewidth}{@{\extracolsep{\fill}}ccrrrr@{}}
\toprule
$\alpha$ & $\beta$ & $c_2$ & $d=2$ & $d=3$ & $d=9$\\
\midrule
$1/4$ & $1/2$ & .72135 & .79651 & .77465 & .72253\\
$1/4$ & $3/4$ & 1.15869 & 1.03168 & 1.17013 & 1.17764\\
$1/10$ & $9/10$ & 1.05458 & .59754 & .73293 & 1.11395\\
$1/2$ & $1/2$ & 1.44270 & 1.44270 & 1.44270 & 1.44270\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{What the ratios mean for a single unit of inventory}
A single unit can be held at A or B. When the unit sells, the channel closes until the next replenishment and the state becomes C. While stocked, four outcomes are possible. No order arrives and the unit is routed to A or B, one order arrives and is filled, or two orders arrive and one is lost. The penalty per lost order is one. A joint law on these four outcomes produces
\[
 \underbrace{(a,b,1-a-b-h,h)}_{\text{demand and routing law}}
 \quad\longmapsto\quad
 \underbrace{(h,(a,b,1-a-b))}_{\text{expected loss and next state}} .
\]
In the benchmark cycles of Sections~4 and 5, the zero-loss choice has $a+b\le1/2$ and rules out a double order. Its companion moves $1/4$ of the probability from retaining stock to sales, assigning $h\le1/4$ to a double order and the rest of that transfer to a single order. Thus the four-outcome laws themselves have total variation $1/4$ within each two-choice menu and at most $1/2$ across stocked states, since each law assigns at least $1/2$ to a single order. Splitting takes the double-order loss from one law and the higher retention probability from the other.

At a season boundary charge one for a residual unit at A and zero elsewhere, remove any remaining unit and replenish according to a fixed location distribution independent of the old state. This implements the seed. A common zero-loss date can also reassign the unit for the weighted readout of Section~5. The policy and outcome rules are fixed. The menus of joint laws can depend on date and location and are specified before evaluation. This example makes no assumption of a stationary demand process, and the construction would require a separate argument under a single demand law shared across locations.

\begin{table}[htbp]
\centering
\caption{Achievable ratios and a common upper bound at the benchmark diameters and unit floor. The final columns give the three-state schedule and the upper-bound parameter $m$.}\label{tab:practice}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}rrrrrrcr@{}}
\toprule
Dates & Two states & Three states & Upper bound & $h$ & Copies & Read & $m$\\
\midrule
12 & 2 & 2 & $10/3$ & 1 & 4 & B & 2\\
52 & 3 & 3 & $376/81$ & 2 & 16 & B & 4\\
365 & 4 & $21/5$ & $4739/729$ & 4 & 52 & B & 6\\
1,000 & 4 & $59/13$ & $5374/729$ & 5 & 79 & A & 6\\
10,000 & 6 & $397/59$ & $187147/19683$ & 8 & 1,111 & A & 9\\
\bottomrule
\end{tabular*}
\end{table}

Table~\ref{tab:practice} takes $h=0,\ldots,14$ active dates after a seed. For two states we try the constant survival probabilities $1/4$ and $1/2$. For three states we take prefixes of the repeated three-date cycle and try both readouts. For a positive shared output $j$, use $\lceil1/j\rceil$ copies with the same readout at each seed, pad any remaining dates by a common zero-loss transition to that state and keep the best feasible ratio in each family. At 365 dates the B readout gives $(j,s)=(5,21)/256$. Its 52 repetitions take 260 dates and reach shared exposure $65/64$. The remaining 105 dates preserve the ratio $21/5$. A better two-state schedule may exist. The table alone cannot establish strict separation.

\topic{Using the spare dates.} At 365 dates we can read B after four active dates in 26 blocks, then read A after five active dates in 39 blocks, all in backward order. The next seed implements the preceding readout, and the final zero-loss date reads A. This uses $26\cdot5+39\cdot6+1=365$ dates. The first type contributes $(5,21)/256$ per copy and the second $(13,59)/1024$. The totals are $(1027,4485)/1024$, giving $345/79\approx4.367$ in place of $4.2$. This gain comes from allocating the available horizon across two lengths. Both schedules respect the same forecast restrictions.

\subsection{What has been verified}
The original development~\cite{formal} proves the root limit for $A_2$, the finite estimates in \eqref{eq:external} and a separation at $(1/4,1/2)$ with alternating labels. The two-state archive proves the two-sided estimate for $A_2$ in Theorem~\ref{th:two} and the upper bound for $D_2$ through \texttt{Forecast.decouplingSup\_two\_isTheta} and \texttt{Forecast.fixedFloorSup\_two\_upper}. The matching fixed-floor lower argument, the general relay region, Lemma~\ref{lem:best} and the joint small-step limit rely on written proofs.

The menu reduction is proved in \texttt{Forecast.Binary.two\_choices}. The same archive proves the block upper bound with rational remainder $40241/10000$ in \texttt{Cert.certified\_upper}, the matching leading coefficient in \texttt{Forecast.ThirdState.sharp\_blocks} and both sides of the second-order estimate in \texttt{Cert.second\_order}. The proof checks all 26 atoms. The finite gap in Corollary~\ref{cor:short} is \texttt{Forecast.FiniteGap.finite\_separation}. The improvement from $2$ to $2/e$, the floor-free block corollary, the general fixed-tail asymptotic argument, the other illustrative finite comparisons and the inventory interpretation are written arguments. The unrestricted tangent bound, pointwise estimate and limit are \texttt{Cert.freeTangent}, \texttt{Cert.free\_ratio} and \texttt{Forecast.ThirdState.sharp\_unrestricted}. The interpolation estimate, the extension of the limit to other positive floors and the unrestricted floor-free root limit are written consequences. Appendix~B describes the verification record.

\section{What the third state changes}
With two states, preserving exposure and collecting loss compete for one centered coordinate. With three, two active values can survive each cycle. At the benchmark diameters this raises the sharp coefficient from $1/\ln4$ to $c$. Even if the identity of the state carrying the least exposure changes at every date, no further increase in that coefficient is possible. What survives the change of reference is the order of the two probability events used to measure continuation value.

The remaining question concerns the frequency with which the split evaluation can collect an excess. At the unit floor we have
\[
 c(\ln T-\ln\ln T)-O(1)\le D_3(T)\le c\ln T+4.0241 .
\]
The lower construction spends order $R$ dates to earn an excess of order $e^{-R/c}$ over $R$ times shared value. The upper argument permits a charge of this size at every date. Can successive dates earn it repeatedly without spending those $R$ dates rebuilding exposure? A uniform bound of order $e^{-R/c}/R$ on $A_3(R)$ would extend the block expansion to arbitrary rows. The necessity of \eqref{eq:region} and the effect of a single stationary demand law also remain open.

\topic{Research process.} Google Co-Scientist contributed the two-diameter analysis, early formal proofs, lower constructions, candidate certificate, terminal change of rows and the proposed extension to changing reference states. OpenAI GPT-6 in Codex assisted with the direct Bellman argument in Section~\ref{sec:unrestricted}, Lean implementation, computational checks and manuscript preparation. The calculations and formal checks address the stated model. Independent review of the correspondence between the statements and the intended application, and an assessment of historical priority, remain outstanding.

\clearpage
\appendix
\section{Formal inputs and reproducible comparisons}
\subsection*{A.1. Finite estimates}
The definitions in the GCS03 namespace take a supremum over at most $n$ states, with unit loss cap and no shared floor. The estimate on the right of \eqref{eq:external} uses the upper envelope for $R\ge2$ in the theorem \emph{decouplingSup\_two\_le\_upper}. The left uses \emph{two\_state\_plateau\_seeded\_lower\_bound}. At $\alpha=1/4$ and $\beta=1/2$ the upper prefactor simplifies to $4/\ln 4$. The finite comparison also uses the block calculation in Theorem~\ref{th:region} and Lemma~\ref{lem:rep}.

A single rate does not give a uniform bound with unit prefactor. In the formal model $A_2(1)=\gamma$, which exceeds $\eta$ for unequal diameters. This finite observation is compatible with the joint limit and with the order in Theorem~\ref{th:two}.

\subsection*{A.2. Which claims require an external input?}
The upper estimate in \eqref{eq:external} certifies the finite comparisons at multipliers 40, 29 and $85/4$, and it gives uniform control as the time step falls. A fixed-parameter estimate with unspecified constants would not suffice for either use. Theorem~\ref{th:two} supplies its own upper and lower arguments. Theorem~\ref{th:region} uses only those arguments and the menus in Table~\ref{tab:menus}. Thus the rate and the strict separation region can be checked without consulting the proof archive.

The first finite example admits an exact check with $N=6{,}455{,}974{,}972{,}121{,}986{,}768{,}073$ repetitions. Check $(N-1)3^{30}<16^{30}\le N3^{30}$ and $186N<4^{40}$. One need only evaluate a single block and the reset identity, since composing $N$ blocks multiplies both values by $N$.

\subsection*{A.3. Reproduction design}
The numerical supplement fixes seed 20261220, uses probabilities on the grid of multiples of $1/40$, and works with exact fractions until displaying logarithmic coefficients. The comparison $p e^{\lambda\alpha/p}\le1$ then reduces to the integer-power comparison
\[
               p^{40p}\le \max\{\alpha^{40\alpha},\beta^{40\beta}\}.
\]
The four multipliers are $4$, $9/2$, $6$ and $10$. The construction checks use $k=1,2,5,12$ cycles and $d=1,2,3,5,9$. Both the original two-state choices and their common terminal seed are included. The test tries both assignments of a maximizing label when there is a tie. It rejects any claimed construction whose actual transition rows exceed either diameter. The numerical grid was chosen to exercise the proof, with no sampling interpretation.

\subsection*{A.4. A uniform bound for any number of states}
For integer $m\ge1$ and $\gamma=\alpha/(1-\beta+\alpha)$ we prove $S_T(i)\le mJ_T(i)+T\gamma^m$. In particular, at the benchmark with unit floor the common upper bound in Table~\ref{tab:practice} is $m+T/3^m$. Taking $m=\lceil\ln T/\ln 3\rceil$ for $T>1$ gives coefficient $1/\ln3$ independently of the state count. For at most three states Theorem~\ref{th:free} improves the asymptotic coefficient. The uniform estimate can still be smaller at short horizons.

At one date set $a=\min_i J_i$, $x=J-a$, $Z=S-ma$ and $E_k=\max_i(Z_i-kx_i)$ for $0\le k\le m$. Use primes for updated values. We claim
\begin{align*}
 E'_0&\le1+\beta E_0+(1-\beta)E_m,\\
 E'_k&\le\alpha E_{k-1}+(\beta-\alpha)E_k+(1-\beta)E_m,\qquad 1\le k\le m.
\end{align*}
At a state attaining $E'_k$, use $p$ for a split continuation maximizer and $q$ for the row of a loss maximizer. Choose any row $r$ at a state attaining $\min J'$. Then $\min J'\ge a+rx$. Bounding one copy of the shared value by the loss maximizer's payoff and the other $k-1$ copies by $a+px$ yields
\[
 E'_k\le pZ-(k-1)px-qx-(m-k)rx .
\]
For $k=0$ use $E'_0\le1+pZ-mrx$.

Sort the mass of $p$ by increasing $x$, splitting atoms where necessary. The overlap of $q$ with $p$ has mass at least $1-\alpha$. Since $x\ge0$, $qx$ dominates the integral of $x$ over the lowest $1-\alpha$ mass. Likewise $rx$ dominates the integral over the lowest $1-\beta$. For $k\ge1$ this charges $m$ copies of $x$ on the lowest $1-\beta$, then $k$ on the next $\beta-\alpha$, and $k-1$ on the top $\alpha$. For $k=0$ only the lowest part is charged. This proves both recurrences.

Weight $E_0$ by $\gamma^m$ and $E_k$ by $(1-\gamma)\gamma^{m-k}$ for $k\ge1$. These nonnegative weights sum to one. Substitution, using $(1-\beta)\gamma=\alpha(1-\gamma)$, leaves each old coefficient unchanged. The weighted sum starts at zero and increases by at most $\gamma^m$ per date. It dominates $E_m=\max_i(S_i-mJ_i)$ because $x$ is nonnegative. This proves the bound.\done

\clearpage
\section{Verification supplement}
\topic{Scope.} Theorem~\ref{th:free} uses the original Bellman equations with attained maxima on any nonempty type of cardinality at most three. The pointwise result assumes $T>0$ and $J_T(i)>0$. The limit uses the unit floor in \texttt{Forecast.fixedFloorSup}. For Theorem~\ref{th:sharp}, \texttt{Cert.Chain} specifies seeds, active dates and common padding. The block supremum requires finite menus. The construction counts the common readout as an extra zero-loss seed. The second-order upper estimate uses $K_0+2$.

The two-choice reduction preserves the attained trajectories from zero. Changing the terminal vectors can require a new menu. The finite separation uses 46,875,987,862 blocks of 33 dates with deterministic B resets. A shorter horizon might also suffice.

\topic{Arithmetic.} The Lean proof keeps the atoms unnormalized until comparison. The change of scale is \texttt{Cert.rescale}. For a logarithm with positive argument $x$, the proof bounds $x$ above by $(q/10^{24})^{2^{30}}$ for a proposed positive integer $q$. Thirty squarings with downward rounding give a certified lower bound on this power. Monotonicity and $\ln y\le y-1$ then give $\ln x\le 2^{30}(q/10^{24}-1)$. The proof checks the integer inequalities in the kernel and handles exact cycle identities separately. Swapping output coordinates reduces the table to 13 atoms with 36 ordered pairs each, including $OO$.

A separate interval calculation gives $2.87489069<\kappa<2.87489070$ and $4.02402097<K<4.02402098$. Its smallest certified mixture margin exceeds $0.00064817$. The archive preserves the earlier, weaker $4.278379$ upper estimate and the failed approaches in the research report. Only the proof terms establish the formal bound. No claim of optimality is made for the number of atoms or the remainder.

\topic{Replay record.} The two archives pin Lean 4.37.0. The two-state archive records 70 named theorems in 23 modules and the three-state archive records 191 in 49 modules. These inventories overlap. Each records two successful module replays and five successful export checks. The transitive axiom reports list only propositional extensionality, quotient soundness and classical choice. Direct object probes for lean4lean, con-ron and con-leche encountered incompatible headers. The archive retains these failures separately from the successful stream checks. Rechecking a digest establishes identity with the recorded bytes. A fresh proof replay additionally requires the pinned toolchain and checkers.

\topic{Reproduction.} Run \texttt{python3 -B check.py} in the extracted archive. It verifies both streams against their receipts, compares eight test transcripts and regenerates the certificate and two plots. Finite schedules use exact fractions. A 90-digit calculation checks the spectral formulas for $k=0,\ldots,80$. See the project guides for fresh proof replays.
\end{document}